\documentclass[11pt,a4paper]{article}
\usepackage[margin=27mm,top=26mm,bottom=28mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage{booktabs}
\usepackage{enumitem}
\usepackage{xcolor}
\usepackage[colorlinks,linkcolor={blue!45!black},citecolor={blue!45!black},urlcolor={blue!45!black},pdfdisplaydoctitle]{hyperref}
\usepackage{xurl}
\hypersetup{pdftitle={Companion to The algebraic geometry of Alexander Grothendieck and its development. Book IV: The Detour through Combinatorial Geometry},
  pdfauthor={Claude Opus 5.5 (Anthropic), effort max}}
\newtheorem{theorem}{Theorem}[section]

\theoremstyle{definition}

\theoremstyle{remark}

\newcommand{\Z}{\mathbb Z}
\newcommand{\QQ}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}

\newcommand{\GL}{\mathrm{GL}}
\newcommand{\SL}{\mathrm{SL}}

\newcommand{\Spec}{\operatorname{Spec}}

\newcommand{\hex}[1]{\href{https://hexagonmath.org/#1}{hexagon:#1}}

\newcommand{\IVid}{2612.03003v3}
\newcommand{\IV}{\hyperlink{bookIV}{IV}}

\makeatletter
\newcommand{\vn}[1]{\@ifundefined{vn@#1}{\PackageError{vrefs}{Book IV label #1 is not defined}{}}{\csname vn@#1\endcsname}}
\newcommand{\vp}[1]{\@ifundefined{vp@#1}{\PackageError{vrefs}{Book IV label #1 is not defined}{}}{\csname vp@#1\endcsname}}
\makeatother
\makeatletter
\@namedef{vn@arr:prop-five-line-parameters}{31.55}\@namedef{vp@arr:prop-five-line-parameters}{894}
\@namedef{vn@awc:thm-matching-parity}{26.24}\@namedef{vp@awc:thm-matching-parity}{687}
\@namedef{vn@bp:thm-paired-pushouts}{5.7}\@namedef{vp@bp:thm-paired-pushouts}{123}
\@namedef{vn@bp:thm-polar-identity}{5.5}\@namedef{vp@bp:thm-polar-identity}{119}
\@namedef{vn@bt:cor-basis-arithmetic}{11.24}\@namedef{vp@bt:cor-basis-arithmetic}{421}
\@namedef{vn@bt:ex-basis-f4-additive}{11.22}\@namedef{vp@bt:ex-basis-f4-additive}{420}
\@namedef{vn@bt:ex-basis-rotation}{11.20}\@namedef{vp@bt:ex-basis-rotation}{420}
\@namedef{vn@bt:ex-conrad-hexagon-action}{11.32}\@namedef{vp@bt:ex-conrad-hexagon-action}{442}
\@namedef{vn@bt:lem-groth-prime-image-fixed}{11.27}\@namedef{vp@bt:lem-groth-prime-image-fixed}{432}
\@namedef{vn@bt:prop-basis-signed-faces}{11.38}\@namedef{vp@bt:prop-basis-signed-faces}{448}
\@namedef{vn@bt:prop-common-edges-gauge}{11.28}\@namedef{vp@bt:prop-common-edges-gauge}{437}
\@namedef{vn@bt:prop-five-determinant-one}{A.4}\@namedef{vp@bt:prop-five-determinant-one}{1378}
\@namedef{vn@bt:prop-five-sign-quotient}{A.5}\@namedef{vp@bt:prop-five-sign-quotient}{1382}
\@namedef{vn@bt:prop-four-sign-quotient}{A.3}\@namedef{vp@bt:prop-four-sign-quotient}{1375}
\@namedef{vn@bt:prop-icosahedral-column-realization}{A.9}\@namedef{vp@bt:prop-icosahedral-column-realization}{1388}
\@namedef{vn@bt:prop-octahedral-column-realization}{A.8}\@namedef{vp@bt:prop-octahedral-column-realization}{1387}
\@namedef{vn@bt:prop-prime-image-orbits}{11.26}\@namedef{vp@bt:prop-prime-image-orbits}{427}
\@namedef{vn@bt:prop-prime-image-reflections}{11.25}\@namedef{vp@bt:prop-prime-image-reflections}{422}
\@namedef{vn@bt:thm-basis-envelope}{11.4}\@namedef{vp@bt:thm-basis-envelope}{411}
\@namedef{vn@bt:thm-basis-functions}{11.6}\@namedef{vp@bt:thm-basis-functions}{412}
\@namedef{vn@bt:thm-basis-symmetries}{11.5}\@namedef{vp@bt:thm-basis-symmetries}{411}
\@namedef{vn@btri:prop-scalar-stabilizer-intersections}{11.40}\@namedef{vp@btri:prop-scalar-stabilizer-intersections}{451}
\@namedef{vn@c20:dimensions}{46.6}\@namedef{vp@c20:dimensions}{1338}
\@namedef{vn@c22:stellar-powers}{48.1}\@namedef{vp@c22:stellar-powers}{1347}
\@namedef{vn@c23:unique-conic}{49.2}\@namedef{vp@c23:unique-conic}{1364}
\@namedef{vn@c78:real-affine-classification}{47.1}\@namedef{vp@c78:real-affine-classification}{1341}
\@namedef{vn@c78:real-order-two-correction}{47.3}\@namedef{vp@c78:real-order-two-correction}{1345}
\@namedef{vn@cfa:thm-canonical-algebra}{8.11}\@namedef{vp@cfa:thm-canonical-algebra}{305}
\@namedef{vn@cg:prop-classical-nine-line}{43.6}\@namedef{vp@cg:prop-classical-nine-line}{1242}
\@namedef{vn@cg:prop-steiner-partitions}{43.14}\@namedef{vp@cg:prop-steiner-partitions}{1260}
\@namedef{vn@cg:thm-hexagons}{43.2}\@namedef{vp@cg:thm-hexagons}{1231}
\@namedef{vn@chi:thm-product-functors}{6.6}\@namedef{vp@chi:thm-product-functors}{180}
\@namedef{vn@cl:thm-A-pairings}{39.12}\@namedef{vp@cl:thm-A-pairings}{1152}
\@namedef{vn@cl:thm-primed-A}{39.14}\@namedef{vp@cl:thm-primed-A}{1155}
\@namedef{vn@cl:thm-sixes-group}{39.4}\@namedef{vp@cl:thm-sixes-group}{1145}
\@namedef{vn@cm:thm-global-unit-descent}{6.24}\@namedef{vp@cm:thm-global-unit-descent}{218}
\@namedef{vn@cm:thm-split-coherence}{6.23}\@namedef{vp@cm:thm-split-coherence}{215}
\@namedef{vn@cor:tri-displacement}{3.11}\@namedef{vp@cor:tri-displacement}{25}
\@namedef{vn@cp:thm-smooth-conic-open}{4.75}\@namedef{vp@cp:thm-smooth-conic-open}{108}
\@namedef{vn@crg:prop-regular-chern}{33.27}\@namedef{vp@crg:prop-regular-chern}{957}
\@namedef{vn@ctt:thm-additive-torsors}{9.13}\@namedef{vp@ctt:thm-additive-torsors}{358}
\@namedef{vn@ctt:thm-product-torsor}{9.14}\@namedef{vp@ctt:thm-product-torsor}{361}
\@namedef{vn@def:flags-filtration}{2.1}\@namedef{vp@def:flags-filtration}{5}
\@namedef{vn@def:tri-family}{3.1}\@namedef{vp@def:tri-family}{19}
\@namedef{vn@dpr:thm-parity-classification}{9.8}\@namedef{vp@dpr:thm-parity-classification}{344}
\@namedef{vn@ecd:thm-perfect-product-duality}{7.8}\@namedef{vp@ecd:thm-perfect-product-duality}{237}
\@namedef{vn@etp:prop-etale-product}{7.14}\@namedef{vp@etp:prop-etale-product}{255}
\@namedef{vn@ex:flags-two-darts}{2.11}\@namedef{vp@ex:flags-two-darts}{11}
\@namedef{vn@fcp:thm-projectors}{33.29}\@namedef{vp@fcp:thm-projectors}{960}
\@namedef{vn@fnt:thm-fano}{8.4}\@namedef{vp@fnt:thm-fano}{285}
\@namedef{vn@gf:thm-generic-tor}{36.33}\@namedef{vp@gf:thm-generic-tor}{1108}
\@namedef{vn@hrf:thm-hurwitz}{26.14}\@namedef{vp@hrf:thm-hurwitz}{663}
\@namedef{vn@igl:prop-eigenspace-gluing}{5.1}\@namedef{vp@igl:prop-eigenspace-gluing}{113}
\@namedef{vn@igl:prop-integral-conjugacy}{5.3}\@namedef{vp@igl:prop-integral-conjugacy}{115}
\@namedef{vn@io:thm-residues}{31.7}\@namedef{vp@io:thm-residues}{868}
\@namedef{vn@io:thm-topological-control}{31.46}\@namedef{vp@io:thm-topological-control}{888}
\@namedef{vn@iqc:prop-no-relative-structure}{6.4}\@namedef{vp@iqc:prop-no-relative-structure}{178}
\@namedef{vn@km:cor-source-polynomials}{42.14}\@namedef{vp@km:cor-source-polynomials}{1222}
\@namedef{vn@km:thm-parity-basis}{42.8}\@namedef{vp@km:thm-parity-basis}{1213}
\@namedef{vn@km:thm-product-factorization}{42.10}\@namedef{vp@km:thm-product-factorization}{1216}
\@namedef{vn@lem:arith-elkies}{35.9}\@namedef{vp@lem:arith-elkies}{1060}
\@namedef{vn@lem:arith-enumeration}{35.10}\@namedef{vp@lem:arith-enumeration}{1061}
\@namedef{vn@lem:flags-chambers}{2.2}\@namedef{vp@lem:flags-chambers}{6}
\@namedef{vn@lem:flags-isotopy}{2.12}\@namedef{vp@lem:flags-isotopy}{12}
\@namedef{vn@lem:flags-manifold}{2.8}\@namedef{vp@lem:flags-manifold}{9}
\@namedef{vn@lem:flags-sheet}{2.3}\@namedef{vp@lem:flags-sheet}{6}
\@namedef{vn@lem:flags-suspension}{2.19}\@namedef{vp@lem:flags-suspension}{15}
\@namedef{vn@lem:tri-affine}{3.9}\@namedef{vp@lem:tri-affine}{22}
\@namedef{vn@lem:tri-level12}{3.8}\@namedef{vp@lem:tri-level12}{21}
\@namedef{vn@lem:tri-star}{3.10}\@namedef{vp@lem:tri-star}{23}
\@namedef{vn@mf:prop-four}{41.11}\@namedef{vp@mf:prop-four}{1190}
\@namedef{vn@nca:thm-parameters}{9.1}\@namedef{vp@nca:thm-parameters}{333}
\@namedef{vn@oc:thm-open-complements}{34.99}\@namedef{vp@oc:thm-open-complements}{1048}
\@namedef{vn@of:thm-splittings}{4.5}\@namedef{vp@of:thm-splittings}{50}
\@namedef{vn@og:thm-paired-groupoids}{4.6}\@namedef{vp@og:thm-paired-groupoids}{52}
\@namedef{vn@oqs:thm-odd-quotient}{26.10}\@namedef{vp@oqs:thm-odd-quotient}{653}
\@namedef{vn@pc:thm-hasse}{37.4}\@namedef{vp@pc:thm-hasse}{1115}
\@namedef{vn@pc:thm-relative-cartier}{37.9}\@namedef{vp@pc:thm-relative-cartier}{1122}
\@namedef{vn@pdm:thm-condensation}{26.29}\@namedef{vp@pdm:thm-condensation}{705}
\@namedef{vn@pfe:thm-equivalence}{8.13}\@namedef{vp@pfe:thm-equivalence}{309}
\@namedef{vn@pfe:thm-norm-torsor}{8.14}\@namedef{vp@pfe:thm-norm-torsor}{312}
\@namedef{vn@pin:thm-rigid-model}{26.1}\@namedef{vp@pin:thm-rigid-model}{630}
\@namedef{vn@pqs:thm-smoothness}{26.26}\@namedef{vp@pqs:thm-smoothness}{696}
\@namedef{vn@pr:prop-reflection-ratio}{40.7}\@namedef{vp@pr:prop-reflection-ratio}{1167}
\@namedef{vn@prop:arith-cleaning}{35.5}\@namedef{vp@prop:arith-cleaning}{1056}
\@namedef{vn@prop:arith-genus}{35.8}\@namedef{vp@prop:arith-genus}{1059}
\@namedef{vn@prop:arith-integral-model}{35.13}\@namedef{vp@prop:arith-integral-model}{1063}
\@namedef{vn@prop:arith-normalized}{35.1}\@namedef{vp@prop:arith-normalized}{1053}
\@namedef{vn@prop:flags-cascade}{2.7}\@namedef{vp@prop:flags-cascade}{8}
\@namedef{vn@prop:flags-darts}{2.18}\@namedef{vp@prop:flags-darts}{15}
\@namedef{vn@prop:flags-fold}{2.16}\@namedef{vp@prop:flags-fold}{14}
\@namedef{vn@prop:flags-orthogonality}{2.10}\@namedef{vp@prop:flags-orthogonality}{11}
\@namedef{vn@prop:group-net-essential-image}{14.2}\@namedef{vp@prop:group-net-essential-image}{499}
\@namedef{vn@prop:pentagon-natural-icosahedron-obstruction}{19.1}\@namedef{vp@prop:pentagon-natural-icosahedron-obstruction}{552}
\@namedef{vn@prop:tri-actions}{3.13}\@namedef{vp@prop:tri-actions}{26}
\@namedef{vn@prop:tri-genus14}{3.24}\@namedef{vp@prop:tri-genus14}{32}
\@namedef{vn@prop:tri-products}{3.15}\@namedef{vp@prop:tri-products}{27}
\@namedef{vn@ptb:thm-pure-boundaries}{7.11}\@namedef{vp@ptb:thm-pure-boundaries}{246}
\@namedef{vn@q:flags-five}{2.21}\@namedef{vp@q:flags-five}{17}
\@namedef{vn@qac:prop-five-axiom-counterexample}{5.22}\@namedef{vp@qac:prop-five-axiom-counterexample}{148}
\@namedef{vn@qcc:thm-equivalence}{10.1}\@namedef{vp@qcc:thm-equivalence}{395}
\@namedef{vn@qd:thm-determinant-orientation}{4.73}\@namedef{vp@qd:thm-determinant-orientation}{104}
\@namedef{vn@qrd:thm-invariant-forms}{26.3}\@namedef{vp@qrd:thm-invariant-forms}{641}
\@namedef{vn@rem:prof-orbit-refinement}{33.26}\@namedef{vp@rem:prof-orbit-refinement}{956}
\@namedef{vn@rf:def-poly-weak}{4.10}\@namedef{vp@rf:def-poly-weak}{58}
\@namedef{vn@rf:ex-period-small-rings}{4.29}\@namedef{vp@rf:ex-period-small-rings}{70}
\@namedef{vn@rf:lem-period-closure}{4.22}\@namedef{vp@rf:lem-period-closure}{65}
\@namedef{vn@rf:lem-ring-wild-descent}{4.60}\@namedef{vp@rf:lem-ring-wild-descent}{90}
\@namedef{vn@rf:prop-bezout-conventions}{4.64}\@namedef{vp@rf:prop-bezout-conventions}{93}
\@namedef{vn@rf:prop-period-affine-orders}{4.28}\@namedef{vp@rf:prop-period-affine-orders}{68}
\@namedef{vn@rf:prop-period-factorization}{4.24}\@namedef{vp@rf:prop-period-factorization}{67}
\@namedef{vn@rf:prop-poly-residue}{4.17}\@namedef{vp@rf:prop-poly-residue}{62}
\@namedef{vn@rf:prop-ring-farey-degree}{4.57}\@namedef{vp@rf:prop-ring-farey-degree}{89}
\@namedef{vn@rf:prop-ring-finite-flat-polygons}{4.62}\@namedef{vp@rf:prop-ring-finite-flat-polygons}{91}
\@namedef{vn@rf:prop-trace-reduction-exact}{4.68}\@namedef{vp@rf:prop-trace-reduction-exact}{98}
\@namedef{vn@rf:sf-bezout-coefficient}{4.65}\@namedef{vp@rf:sf-bezout-coefficient}{95}
\@namedef{vn@rf:thm-period-rings}{4.8}\@namedef{vp@rf:thm-period-rings}{56}
\@namedef{vn@rf:thm-poly-adjoint-supports}{4.9}\@namedef{vp@rf:thm-poly-adjoint-supports}{57}
\@namedef{vn@rf:thm-poly-five}{4.11}\@namedef{vp@rf:thm-poly-five}{59}
\@namedef{vn@rf:thm-poly-integral}{4.13}\@namedef{vp@rf:thm-poly-integral}{60}
\@namedef{vn@rf:thm-poly-seventyeight}{4.12}\@namedef{vp@rf:thm-poly-seventyeight}{59}
\@namedef{vn@rf:thm-ring-integral-descent}{4.15}\@namedef{vp@rf:thm-ring-integral-descent}{60}
\@namedef{vn@rf:thm:six-point-reconstruction}{4.2}\@namedef{vp@rf:thm:six-point-reconstruction}{48}
\@namedef{vn@rn:thm-polynomial-law}{5.14}\@namedef{vp@rn:thm-polynomial-law}{137}
\@namedef{vn@rn:thm-quadratic-norm}{5.12}\@namedef{vp@rn:thm-quadratic-norm}{135}
\@namedef{vn@rn:thm-towers}{5.15}\@namedef{vp@rn:thm-towers}{139}
\@namedef{vn@rop:thm-regular-local-closed}{12.2}\@namedef{vp@rop:thm-regular-local-closed}{460}
\@namedef{vn@rs:thm-constructible-descent}{36.26}\@namedef{vp@rs:thm-constructible-descent}{1100}
\@namedef{vn@rs:thm-section-scheme}{36.10}\@namedef{vp@rs:thm-section-scheme}{1084}
\@namedef{vn@scc:thm-strict-comparison}{6.7}\@namedef{vp@scc:thm-strict-comparison}{184}
\@namedef{vn@sge:prop-graph-euler}{31.65}\@namedef{vp@sge:prop-graph-euler}{909}
\@namedef{vn@st:thm-transport}{38.1}\@namedef{vp@st:thm-transport}{1135}
\@namedef{vn@thm:abstract-cube-intrinsic-groupoids}{25.5}\@namedef{vp@thm:abstract-cube-intrinsic-groupoids}{620}
\@namedef{vn@thm:arith-log-belyi}{35.16}\@namedef{vp@thm:arith-log-belyi}{1067}
\@namedef{vn@thm:arith-mordell}{35.11}\@namedef{vp@thm:arith-mordell}{1062}
\@namedef{vn@thm:arith-s-unit}{35.12}\@namedef{vp@thm:arith-s-unit}{1063}
\@namedef{vn@thm:arith-siegel}{35.15}\@namedef{vp@thm:arith-siegel}{1066}
\@namedef{vn@thm:coherent-bitorsors-full-faithful}{14.1}\@namedef{vp@thm:coherent-bitorsors-full-faithful}{498}
\@namedef{vn@thm:conv-chain-boundary}{32.16}\@namedef{vp@thm:conv-chain-boundary}{919}
\@namedef{vn@thm:conv-cosets}{32.17}\@namedef{vp@thm:conv-cosets}{919}
\@namedef{vn@thm:conv-symmetry}{32.27}\@namedef{vp@thm:conv-symmetry}{925}
\@namedef{vn@thm:conv-two-point}{32.21}\@namedef{vp@thm:conv-two-point}{922}
\@namedef{vn@thm:cs-working-cap-exact}{34.11}\@namedef{vp@thm:cs-working-cap-exact}{974}
\@namedef{vn@thm:cs-working-cap-finite-jets}{34.10}\@namedef{vp@thm:cs-working-cap-finite-jets}{973}
\@namedef{vn@thm:cs-working-collar-explicit}{34.18}\@namedef{vp@thm:cs-working-collar-explicit}{980}
\@namedef{vn@thm:cs-working-collar-nonorder}{34.17}\@namedef{vp@thm:cs-working-collar-nonorder}{979}
\@namedef{vn@thm:cs-working-radius-domain}{34.6}\@namedef{vp@thm:cs-working-radius-domain}{971}
\@namedef{vn@thm:cs-working-radius-graph}{34.8}\@namedef{vp@thm:cs-working-radius-graph}{972}
\@namedef{vn@thm:cs-working-toric-fibers}{34.14}\@namedef{vp@thm:cs-working-toric-fibers}{977}
\@namedef{vn@thm:cs-working-toric-isotopy}{34.16}\@namedef{vp@thm:cs-working-toric-isotopy}{978}
\@namedef{vn@thm:cubic-bicarre-envelope}{25.7}\@namedef{vp@thm:cubic-bicarre-envelope}{624}
\@namedef{vn@thm:cubic-double-six-complement}{17.1}\@namedef{vp@thm:cubic-double-six-complement}{520}
\@namedef{vn@thm:cubic-ordinary-hexagon-counts}{18.10}\@namedef{vp@thm:cubic-ordinary-hexagon-counts}{548}
\@namedef{vn@thm:cubic-partial-section-model}{16.1}\@namedef{vp@thm:cubic-partial-section-model}{513}
\@namedef{vn@thm:cubic-sixers-weyl-action}{16.2}\@namedef{vp@thm:cubic-sixers-weyl-action}{514}
\@namedef{vn@thm:cubic-square-envelope}{21.2}\@namedef{vp@thm:cubic-square-envelope}{570}
\@namedef{vn@thm:degree-two-kummer-products}{27.7}\@namedef{vp@thm:degree-two-kummer-products}{756}
\@namedef{vn@thm:directed-pentagon-icosahedron}{19.2}\@namedef{vp@thm:directed-pentagon-icosahedron}{553}
\@namedef{vn@thm:even-clifford-conic-obstruction}{27.4}\@namedef{vp@thm:even-clifford-conic-obstruction}{745}
\@namedef{vn@thm:farey-global-sign-map}{4.70}\@namedef{vp@thm:farey-global-sign-map}{102}
\@namedef{vn@thm:five-kummer-generators}{27.6}\@namedef{vp@thm:five-kummer-generators}{753}
\@namedef{vn@thm:flags-algorithm}{2.20}\@namedef{vp@thm:flags-algorithm}{16}
\@namedef{vn@thm:flags-cascades}{2.13}\@namedef{vp@thm:flags-cascades}{12}
\@namedef{vn@thm:flags-equivalence}{2.15}\@namedef{vp@thm:flags-equivalence}{14}
\@namedef{vn@thm:flags-recognition}{2.9}\@namedef{vp@thm:flags-recognition}{9}
\@namedef{vn@thm:integral-universal-cohomology-ring}{29.17}\@namedef{vp@thm:integral-universal-cohomology-ring}{825}
\@namedef{vn@thm:kneser-pentad-incidence-duality}{23.5}\@namedef{vp@thm:kneser-pentad-incidence-duality}{602}
\@namedef{vn@thm:polygon-common-arc-gluing}{13.1}\@namedef{vp@thm:polygon-common-arc-gluing}{472}
\@namedef{vn@thm:polygon-interior-diagonal-subdivisions}{13.17}\@namedef{vp@thm:polygon-interior-diagonal-subdivisions}{488}
\@namedef{vn@thm:polygon-three-good-vertices}{13.5}\@namedef{vp@thm:polygon-three-good-vertices}{476}
\@namedef{vn@thm:prof-A4}{33.2}\@namedef{vp@thm:prof-A4}{939}
\@namedef{vn@thm:prof-index}{33.1}\@namedef{vp@thm:prof-index}{938}
\@namedef{vn@thm:projective-finite-chern-exponent}{28.1}\@namedef{vp@thm:projective-finite-chern-exponent}{775}
\@namedef{vn@thm:projective-negative-even-exponent-minimal-rank}{28.5}\@namedef{vp@thm:projective-negative-even-exponent-minimal-rank}{798}
\@namedef{vn@thm:projective-optimal-uniform-chern-rank}{28.4}\@namedef{vp@thm:projective-optimal-uniform-chern-rank}{787}
\@namedef{vn@thm:scaled-whitney-recursion}{27.1}\@namedef{vp@thm:scaled-whitney-recursion}{738}
\@namedef{vn@thm:split-pinning-equivalence}{26.39}\@namedef{vp@thm:split-pinning-equivalence}{727}
\@namedef{vn@thm:symmetric-hexagon-torsor-model}{20.3}\@namedef{vp@thm:symmetric-hexagon-torsor-model}{560}
\@namedef{vn@thm:theta-separation}{12.5}\@namedef{vp@thm:theta-separation}{466}
\@namedef{vn@thm:three-net-closure-inverses}{14.3}\@namedef{vp@thm:three-net-closure-inverses}{499}
\@namedef{vn@thm:three-net-eight-all-coordinates}{14.4}\@namedef{vp@thm:three-net-eight-all-coordinates}{500}
\@namedef{vn@thm:three-splittings-quadratic-classification}{15.1}\@namedef{vp@thm:three-splittings-quadratic-classification}{504}
\@namedef{vn@thm:tri-arithmetic}{3.5}\@namedef{vp@thm:tri-arithmetic}{20}
\@namedef{vn@thm:tri-displaced-star}{3.23}\@namedef{vp@thm:tri-displaced-star}{31}
\@namedef{vn@thm:tri-envelope}{3.21}\@namedef{vp@thm:tri-envelope}{30}
\@namedef{vn@thm:tri-kernel}{3.7}\@namedef{vp@thm:tri-kernel}{20}
\@namedef{vn@thm:tri-surfaces}{3.4}\@namedef{vp@thm:tri-surfaces}{20}
\@namedef{vn@thm:tri-torus}{3.19}\@namedef{vp@thm:tri-torus}{28}
\@namedef{vn@thm:trialitarian-all-flag-groupoids}{24.2}\@namedef{vp@thm:trialitarian-all-flag-groupoids}{607}
\@namedef{vn@thm:unit-vector-top-class}{27.2}\@namedef{vp@thm:unit-vector-top-class}{742}
\@namedef{vn@thm:universal-generic-restriction}{30.5}\@namedef{vp@thm:universal-generic-restriction}{839}
\@namedef{vn@thm:vector-bundle-universal-quadratic-ring}{29.13}\@namedef{vp@thm:vector-bundle-universal-quadratic-ring}{819}
\@namedef{vn@tqp:thm-scalar-section}{5.31}\@namedef{vp@tqp:thm-scalar-section}{167}
\@namedef{vn@trc:thm-three-regions}{12.4}\@namedef{vp@trc:thm-three-regions}{463}
\makeatother

\begin{document}
\thispagestyle{plain}
\begin{center}
{\large Companion to\par}
\vspace{4pt}
{\LARGE\bfseries The algebraic geometry of Alexander Grothendieck\\ and its development. Book~IV: The Detour through\\ Combinatorial Geometry\par}
\vspace{6pt}
{\large Maps, regular polyhedra over rings and finite fields, cyclotomy and quadratic forms\par}
\vspace{12pt}
{\normalsize AI-created by Claude Opus~5.5 (Anthropic), effort max, from Book~IV,\\
AI-created by GPT-6 Astra (OpenAI), ChatGPT Pro mode. No human has checked the mathematics.\par}
\vspace{4pt}
{\small 17 December 2026\par}
\end{center}

\begin{abstract}
\noindent Book~IV of the series on Grothendieck's mathematics (\hex{\IVid}, 1491 pages) develops his manuscripts on maps,
regular figures and their arithmetic. This companion gives its principal results with their proofs. Grothendieck asked which
finite sets with involutions are the flag sets of cell decompositions of manifolds: three finite conditions characterize them,
recognizing them is decidable in dimensions at most four and undecidable from dimension six on, and the maps between such decompositions are
classified up to isotopy by the maps they induce on flags (first in \hex{2612.00478v1}). Over a ring additively generated by its units, his additive presentation of the plane by
basis triangles is exact exactly when the graph on primitive vectors joining any two that form a
basis is connected, which fails for continuous functions on the circle (first in
\hex{2612.00481v1}); his fixed-vector lemma holds under his full hypothesis. The parameters of regular polygons over rings form an affine scheme over \(\Z\) with nonreduced fibres;
his bijectivity question for regular affine figures has a negative answer, by a configuration of 25 points over \(\mathbb F_5\)
(first in \hex{2612.00011v1}); regular cyclic vertex systems over \(\Z\) exist exactly for triangles and squares. Two
triangulations of genus \(24m^2+1\) on one vertex set realize his conditions for simultaneous triangulations, with
noncongruence modular kernels for \(m>1\) (first in \hex{2612.00009v2}).
Of his other questions, the symmetry of his convolution conditions holds exactly for abelian groups, his ten Kummer products
span a space of dimension seven, his cyclic condition on three-nets does not force associativity, and removing a collar from
a hyperbolic surface need not increase its metric. The other new results of Book~IV are placed at their pages. The tome is on Hexagon at \url{https://hexagonmath.org/2612.03003} and on
openmaths.org at \url{https://openmaths.org/research/grothendieck/iv/}.
\end{abstract}

\section*{About Book IV and this companion}
\addcontentsline{toc}{section}{About Book IV and this companion}

The series \emph{The algebraic geometry of Alexander Grothendieck and its development} is a reference work, in books and
tomes, on Grothendieck's mathematics and on his manuscripts in the Montpellier archive, which it cites by cote and scan. Each
tome states what a manuscript claims, proves what holds, corrects what does not, and carries the mathematics forward to the
present literature; its section \emph{New findings} lists the new results with the pages of their proofs.
Book~IV, \emph{The Detour through Combinatorial Geometry} \cite{IV}, was written by GPT-6 Astra (OpenAI), ChatGPT Pro mode,
in December 2026. Its manuscripts are those of Grothendieck's combinatorial years: the \(n\)-cartes cellulaires of cote~76
(about 1977) \cite{GrothCote76}, where he describes cell decompositions of manifolds by their flags; the notes of cote~79
(from 1980) on regular triangulated surfaces and free modules of rank two over \(\Z/n\) and \(\Z\) \cite{GrothCote79}; the
regular polygons and polyhedra over rings of cotes~70, 72 and~78 \cite{GrothCote70,GrothCote72,GrothCote78}; the cubical
complexes of cote~74 \cite{GrothCote74}; the \emph{Jeux de position} of cote~68 \cite{GrothCote68}; the product-one systems of
cote~85 \cite{GrothCote85}; and the leaves of cote~81 and the \emph{Esquisse} dossier of cote~119 on spherical maps
\cite{GrothCote81,GrothCote119}. To\"en has drawn attention to how little the manuscripts on regular polyhedra have been read,
and to the volume \emph{Digressions combinatoires} that Grothendieck planned within his \emph{R\'eflexions math\'ematiques}
\cite[18:57--19:34; 71:27--72:18]{ToenBnFSMF2025}; the \emph{Esquisse} connects his courses on the cube and the icosahedron
with his work on maps \cite[\S3, p.~14; \S4, p.~21]{GrothendieckEsquisse1997}.

\paragraph{How results are cited.} ``\IV, Theorem~\vn{thm:flags-recognition} (p.~\vp{thm:flags-recognition})'' is statement
\vn{thm:flags-recognition} of Book~IV at \hex{\IVid}, on its printed page \vp{thm:flags-recognition}. Several results of
Book~IV were posted earlier as papers of ours; for these we add ``first posted as hexagon:\dots''. Human work is cited at the
page.

\paragraph{What is here.} Sections~\ref{sec:flags}--\ref{sec:mordell} give the key results with their proofs, in this order:
Grothendieck's cartographic question; his basis triangles and fixed-vector lemma; regular figures over rings; simultaneous
triangulations; and rational points through Belyi maps. Section~\ref{sec:questions} gives his other questions that Book~IV
answers, Section~\ref{sec:placed} places the other new results at their pages, chapter by chapter, and Section~\ref{sec:open} says
what is open.

\paragraph{How this was checked.} This companion was written by Claude Opus~5.5 (Anthropic) at effort max. Its writer read in
full every chapter of Book~IV that carries a key result (its statements, its proofs and the lemmas the proofs use), and the
statements of everything else. Each proof below follows the proof in Book~IV and was checked against it step by step; where a
step rests on a point-set lemma, the lemma is stated and its page given. The finite facts of Sections~\ref{sec:regular},
\ref{sec:tri} and~\ref{sec:questions} (the 25-point configuration with its group and residues; the triangulations for \(m=1\)
and \(m=5\) with their counts, links, groups and distance three; the factorization of the polygon polynomials, their reductions
and the integral Cassini relation; the generating pairs of \(A_4\) and the orders of the three images of the elementary
operations; the invariant graphs on the twelve pentagons and the directed icosahedra) were also recomputed by independent
programs. No human has checked the mathematics of Book~IV or
of this companion.
\section{Grothendieck's cartographic question}\label{sec:flags}

\paragraph{The question.} In cote~76, scans~36--42, Grothendieck describes a cell decomposition of a manifold by its flags of
incident cells, with the operations that change one member of a flag, and on scan~43 he asks which finite data of this kind
arise \cite{GrothCote76}. Book~IV answers the question for cell decompositions in which the cells are attached along
``normalized'' balls, a class that keeps repeated incidences (the two ends of an edge may be the same vertex).

\paragraph{The objects.} An \emph{admissible filtration of length \(n\)} (\IV, Definition~\vn{def:flags-filtration},
p.~\vp{def:flags-filtration}) is a compact Hausdorff space \(X\) with closed subspaces
\(\varnothing=X_{-1}\subset X_0\subset\dots\subset X_n=X\) and finitely many characteristic maps \(a_e:D^i_e\to X_i\) from
closed topological balls, with finite point fibres, each mapping its interior homeomorphically onto an open component of
\(X_i\setminus X_{i-1}\) and its boundary into \(X_{i-1}\); \(X_i\) carries the quotient topology of the attachment;
recursively, the inverse images of the lower skeleta in the disjoint union of the boundaries \(\partial D^i_e\) (the
\emph{normalized boundaries}) form an admissible filtration of length \(i-1\), and the boundary map is a covering over every
open lower cell. A \emph{filtered \(n\)-manifold} is such a filtration with \(X\) a closed topological \(n\)-manifold.

A flag ending at an \(i\)-cell is a flag of its normalized boundary followed by the cell, so occurrences are kept; write
\(E_i(X)\) for the set of these flags. Changing the member of rank \(k<i\) gives involutions \(\sigma_0,\dots,\sigma_{i-1}\), and
in a manifold a flag of rank \(n-1\) has two top incidences, giving \(\sigma_n\) on \(E_n(X)\). Put
\[
 G_n=\langle\sigma_0,\dots,\sigma_n\mid \sigma_i^2=1,\ \sigma_i\sigma_j=\sigma_j\sigma_i\ (|i-j|\ge2)\rangle .
\]
A \emph{finite cartographic set} is a finite \(G_n\)-set on which every \(\sigma_i\) is fixed-point-free. For a finite set \(Q\)
with involutions \(r_0,\dots,r_d\), the \emph{chamber space} is
\[
 K_d(Q)=(Q\times\Delta^d)/\!\sim,\qquad (q,t)\sim(r_kq,t)\ \text{ when } t_k=0 ,
\]
one simplex for each element, glued along faces by the involutions. For a cartographic set \(F\) put
\(H_i=\langle\sigma_{i+1},\dots,\sigma_n\rangle\), \(F_i=F/H_i\) and \(L_i=\langle\sigma_0,\dots,\sigma_{i-1}\rangle\), which acts
on \(F_i\). For an \(L_i\)-orbit \(O\subset F_i\), the proposed boundary of the corresponding \(i\)-cell is \(B(i,O)=K_{i-1}(O)\),
and its incidence maps are \(q_{i,O,j}:O/\langle\sigma_{j+1},\dots,\sigma_{i-1}\rangle\to F_j\) for \(j<i\). Finally, a finite
pure \(d\)-dimensional simplicial complex \(L\) satisfies \(\mathcal M_d\) when the link of every nonempty simplex \(\tau\) has the
integral homology of \(S^{d-\dim\tau-1}\), and every vertex link is simply connected if \(d\ge3\).

\begin{theorem}[\IV, Theorem~\vn{thm:flags-recognition}, p.~\vp{thm:flags-recognition}; first posted as \hex{2612.00478v1}, Theorem~A]
\label{thm:flags-recognition}
Let \(n\ge1\). A nonempty finite cartographic set \(F\) is the full flag set of a filtered \(n\)-manifold if and only if
\begin{enumerate}[label=\textup{(\Alph*)},leftmargin=3em]
\item[\textup{(S)}] every \(B(i,O)\) is homeomorphic to \(S^{i-1}\);
\item[\textup{(R)}] every \(q_{i,O,j}\) restricts to a bijection of each \(L_j\)-orbit onto its image orbit;
\item[\textup{(M)}] the face-poset subdivision of \(K_n(F)\) satisfies \(\mathcal M_n\).
\end{enumerate}
The realization is obtained by attaching the cones over the \(B(i,O)\) by unchanged coordinates; its underlying space is
\(K_n(F)\), its lower flag sets are the \(F_i\), and it is connected exactly when \(G_n\) acts transitively on \(F\).
\end{theorem}

Two facts are used. First (\IV, Lemma~\vn{lem:flags-chambers}, p.~\vp{lem:flags-chambers}, after Vince's colored chambers
\cite[\S2, pp.~3--4]{Vince1983} and Voevodsky's orbit model \cite[\S2.0]{Voevodsky1990}): \(K_d(Q)\) is compact Hausdorff, each
closed chamber embeds, the faces of colour set \(I\) are indexed by \(Q/\langle r_k:k\notin I\rangle\), and the part of \(K_n(F)\)
of colours at most \(i\) arises from the part of colours at most \(i-1\) by attaching one cone \(CB(i,O)\) for each
\(L_i\)-orbit \(O\subset F_i\), along the maps \(q_{i,O,j}\) with unchanged coordinates. Indeed a point whose positive
coordinates have index set \(I\) may be moved only by the \(r_k\) with \(k\notin I\), so its class is one coordinate vector with
an orbit of labels; the relation is closed and the quotient is Hausdorff. Second (\IV, Lemma~\vn{lem:flags-manifold},
p.~\vp{lem:flags-manifold}): the realization of a finite pure \(d\)-complex is a topological manifold without boundary exactly
when \(\mathcal M_d\) holds. For \(d\ne4\) this is Edwards's link criterion \cite[\S8, pp.~118--119]{Edwards1980}; for \(d=4\),
edge links are homology \(2\)-manifolds with circle vertex links, hence \(2\)-spheres \cite[Theorem~5.1, pp.~15--16]{PutmanSurfaces},
and vertex links are simply connected homology \(3\)-spheres, hence \(3\)-spheres by Perelman's theorem
\cite[Corollary~0.2(a), p.~6]{MorganTian2007}.

\begin{proof}
\emph{Necessity.} For a filtered \(n\)-manifold, \(F=E_n(X)\) is a cartographic set, truncation identifies \(E_i(X)\) with
\(F/H_i\), the \(L_i\)-orbits are the normalized \(i\)-cells, and the map from each normalized lower boundary cell to its target
cell is bijective on incidence flags (\IV, Proposition~\vn{prop:flags-cascade}, p.~\vp{prop:flags-cascade}; the residues are
connected because, over \(\mathbb F_2\), a sum of facets of a closed pseudomanifold is a cycle exactly when its coefficients agree
across codimension-one faces). The last statement is (R). Compatible chamber coordinates identify the boundary of a normalized
\(i\)-ball with \(B(i,O)\), which proves (S), and identify \(X\) with \(K_n(F)\), so (M) follows from the second fact.

\emph{Sufficiency.} Induct on \(n\), the case of dimension zero being a finite discrete set, and inside it on the skeleta:
start from \(X_0=F_0\) and attach the cones of the first fact in increasing dimension. Fix \(Q=O\subset F_i\) and put
\(D_j=Q/\langle\sigma_{j+1},\dots,\sigma_{i-1}\rangle\) and \(\phi_j=q_{i,O,j}:D_j\to F_j\). For an \(L_j\)-orbit \(U\subset D_j\)
with image \(V\), (R) makes \(\phi_j|_U\) an equivariant bijection, so unchanged coordinates give homeomorphisms
\(K_{j-1}(U)\to B(j,V)\), which are spheres by (S). Condition (R) is inherited by \(Q\): for \(j<\ell<i\), the bijection
\(U\to\phi_\ell(U)\) for an orbit \(U\subset D_\ell\) and the bijection \(\phi_j\) on lower orbits form a commuting square with the
residual map to \(D_j\), which is therefore bijective. The space \(K_{i-1}(Q)\) is a sphere by (S), and for \(i\ge2\) every
generator acts on \(Q\) without fixed points: a fixed label would leave the interior of a facet with a single incident chamber,
with the local homology of a boundary point, impossible in a sphere. By the second fact this sphere satisfies
\(\mathcal M_{i-1}\), so the induction on the dimension applies to \(Q\) and gives an admissible filtration of \(B(i,O)\) with
lower flag sets the \(D_j\). (For \(i=1\), (S) says that the \(\sigma_0\)-orbit \(Q\) has two points: the ends of an interval.)
Each normalized boundary \(j\)-cell is identified with its target cell, completely and with colours, by \(\phi_j|_U\); coning
gives a homeomorphism of normalized balls, so the attaching map is a disjoint union of homeomorphisms over each open lower cell,
hence a covering with finite fibres. By (S) the new cone is a ball, and the first fact gives its open interior. The resulting
space is \(K_n(F)\), which is a manifold by (M) and the second fact; its flags are the chamber labels with their adjacent
changes, so it realizes \(F\). Its components are the components of the chamber adjacency graph, which are the \(G_n\)-orbits.
\end{proof}

Condition (R) is the orthogonality axiom of Cardoze, Miller and Phillips: it holds exactly when
\(L_jf\cap H_jf=\{f\}\) for all \(f\in F\) and \(1\le j<n\) (\IV, Proposition~\vn{prop:flags-orthogonality},
p.~\vp{prop:flags-orthogonality}; \cite[Definition~3, p.~6; Theorem~3, p.~9]{Cardoze2006}). Neither (S) nor (R) can be dropped
in favour of the chamber space alone: for \(F=\{a,b\}\) with \(\sigma_0,\sigma_1,\sigma_2\) all exchanging \(a\) and \(b\), the
space \(K_2(F)\) is a \(2\)-sphere, the double of a triangle, yet \(F_1\) is a point, so the proposed edge has a one-point
boundary and (S) fails, and \(L_1a\cap H_1a=\{a,b\}\), so (R) fails (\IV, Example~\vn{ex:flags-two-darts},
p.~\vp{ex:flags-two-darts}).

\paragraph{Maps.} An \emph{admissible map} \(f:X\to Y\) is a continuous map with finite fibres, \(f^{-1}(Y_i)=X_i\), that is a
covering on each open stratum; a \emph{cascade map} is a family \(\psi_i:E_i(X)\to E_i(Y)\) commuting with the truncations and
the involutions.

\begin{theorem}[\IV, Theorem~\vn{thm:flags-cascades}, p.~\vp{thm:flags-cascades}; first posted as \hex{2612.00478v1}, Theorem~E]
\label{thm:flags-cascades}
For admissible filtrations \(X,Y\), a cascade map is induced by an admissible map if and only if it is bijective on every
internal orbit onto its image orbit. Two admissible maps \(f,g\) with the same cascade satisfy \(f=g\circ h\) for a unique
filtration-preserving homeomorphism \(h\) of \(X\) fixing every flag, and \(h\) is isotopic to the identity through such
homeomorphisms. Hence cascades classify admissible maps up to isotopy.
\end{theorem}

\begin{proof}
The key point is a finite-sheet extension (\IV, Lemma~\vn{lem:flags-sheet}, p.~\vp{lem:flags-sheet}): if \(S,T\) are closed
balls, \(u:S\to Y\), \(v:T\to Y\) have finite point fibres and \(h:\operatorname{Int}S\to\operatorname{Int}T\) is a homeomorphism
with \(vh=u\), then \(h\) extends uniquely to a homeomorphism \(S\to T\) over \(Y\): near a boundary point, the cluster set of
\(h\) is connected and lies in a finite fibre of \(v\), so it is a point. Hence an admissible map lifts uniquely on each
normalized ball, and its cascade is bijective on incidence orbits. Conversely, on chamber coordinates send \([q,t]\) to
\([\psi_i(q),t]\) and cone; compatibility with truncation says that these maps agree on lower incidences, so they descend to an
admissible map. For \(f,g\) with the same cascade, \(h_e=g_e^{-1}f_e\) on each open cell extends to the closed balls and
descends to \(h\); a flag-fixing filtration-preserving homeomorphism is isotopic to the identity by Alexander's deformation
\(x\mapsto t\,a(x/t)\) on each ball, by induction over the skeleta \cite[pp.~406--407]{Alexander1923}
(\IV, Lemma~\vn{lem:flags-isotopy}, p.~\vp{lem:flags-isotopy}). An isotopy cannot change the cascade, since a continuous family of
maps between finite sets is constant.
\end{proof}

Restricting to maps that are local homeomorphisms off the codimension-two skeleton gives an equivalence of categories between
filtered \(n\)-manifolds with these maps modulo isotopy and finite cartographic sets satisfying (S), (R), (M) with equivariant
maps bijective on each \(L_n\)-orbit; a quasi-inverse sends \(F\) to \(K_n(F)\) (\IV, Theorem~\vn{thm:flags-equivalence},
p.~\vp{thm:flags-equivalence}, first posted as \hex{2612.00478v1}, Theorem~C). The passage to isotopy classes cannot be omitted.
For the continuous morphisms of maps used by Jones and Singerman \cite[p.~279]{JonesSingerman1978}, the functor to darts has a
nontrivial kernel on automorphisms: the twist \((r,\theta)\mapsto(r,\theta+c(1-r))\), \(0<c<1\), of a disc inside a face, the
identity outside it, fixes every dart. So the dart functor is not faithful on these morphisms, and the equivalences stated in
their Proposition~5.5 \cite[p.~293]{JonesSingerman1978} hold once morphisms are taken up to isotopy (\IV,
Proposition~\vn{prop:flags-darts}, p.~\vp{prop:flags-darts}).

\paragraph{Deciding the conditions.} Here \(n\) is the dimension of the manifold, so the sphere tests in (S) are in dimensions
up to \(n-1\), and (M) asks for homology spheres and simply connected vertex links in the face-poset subdivision of an
\(n\)-dimensional complex.

\begin{theorem}[\IV, Theorem~\vn{thm:flags-algorithm}, p.~\vp{thm:flags-algorithm}; first posted as \hex{2612.00478v1}, Theorem~B]
\label{thm:flags-algorithm}
For each fixed \(n\) with \(1\le n\le4\), an algorithm decides whether a finite cartographic set is the flag set of a filtered
\(n\)-manifold. For each fixed \(n\ge6\) the problem is undecidable.
\end{theorem}

\begin{proof}
Orbits, quotients and the subdivision are finite, condition (R) is a finite orbit comparison, and integral homology of a finite
complex is computed by Smith normal form. Spheres of dimension at most two are recognized by their homology and circle vertex
links. In dimension three, after the vertex links are recognized as \(2\)-spheres, recognition of the \(3\)-sphere is decidable
by Rubinstein's algorithm \cite{Rubinstein1995}, in the form proved by Thompson \cite[Theorem~1, p.~613]{Thompson1994}. This
decides (S) for \(n\le4\). For (M) when \(n=4\), the vertex links must be simply connected homology \(3\)-manifolds whose own
links are \(2\)-spheres, that is \(3\)-spheres by Perelman's theorem, and these are recognized by the same algorithm.

For \(n\ge6\) put \(d=n-1\ge5\). Novikov constructed an effective family of closed triangulated \(d\)-manifolds, each either a
sphere or with nontrivial fundamental group, for which no algorithm decides which \cite[\S10, pp.~169--171, Lemmas~1--2]{VolodinKuznetsovFomenko1974}.
For such \(P\), let \(L\) be the simplicial suspension. Its flag set \(F(L)\) is cartographic and \(K_n(F(L))\) is homeomorphic
to \(L\) (\IV, Lemma~\vn{lem:flags-suspension}, p.~\vp{lem:flags-suspension}). If \(P\) is a sphere, so is \(L\) and \(F(L)\) is
recognized. If \(\pi_1(P)\ne1\), neither suspension point has a manifold neighbourhood: a punctured cone neighbourhood of an apex
retracts to \(P\), so a Euclidean chart would make \(\pi_1(P)\) trivial. A recognition algorithm would therefore decide Novikov's
alternative.
\end{proof}

The two thresholds are those of sphere recognition one dimension lower: the \(3\)-sphere is algorithmically recognizable,
which gives \(n\le4\), and recognition of the \(d\)-sphere is undecidable for \(d\ge5\), which gives \(n\ge6\). For \(n=5\) the
criterion still holds, but its tests now include the recognition of \(4\)-spheres and the simple connectivity of
four-dimensional vertex links, and whether \(4\)-sphere recognition is decidable is itself open
\cite[Introduction]{JoswigLutzTsuruga2022}. Book~IV leaves the case open and does not claim that it is equivalent to
\(4\)-sphere recognition (\IV, Question~\vn{q:flags-five}, p.~\vp{q:flags-five}; Section~\ref{sec:open}). Markov's theorem that
the homeomorphism problem for \(4\)-manifolds is undecidable \cite{Markov1958} is a different question: it asks whether two given
manifolds are homeomorphic, not whether one is a sphere.
\section{Basis triangles and the fixed-vector lemma}\label{sec:basis}

\paragraph{The question.} In cote~79 Grothendieck proposes to reconstruct the plane \(A^2\) over a ring \(A\) from its
\emph{basis triangles} \(\{a,b,-a-b\}\), \((a,b)\) a basis: archive pp.~80--81 sketch the reconstruction and mark an
elementary-generation step for checking (scans~81--82), p.~81 records partial addition and unit equivariance, p.~82 (scan~83) writes down an
abelian presentation and asks whether it is exact, and p.~83 (scan~84) discusses additive automorphisms \cite{GrothCote79}.

Let \(A\) be a nonzero commutative ring. A vector \(a=(a_1,a_2)^t\in A^2\) is \emph{primitive} if \(Aa_1+Aa_2=A\). The
\emph{basis graph} \(\mathcal B(A)\) has the primitive vectors as vertices, \(a\) and \(b\) joined when \(\det(a,b)\) is a unit;
\(\mathcal C(A)\) is its set of components. Grothendieck's presentation is the abelian group \(\mathcal U(A^2)\) with a generator
\([a]\) for each primitive \(a\) and the relations \([-a]=-[a]\) and \([a+b]=[a]+[b]\) whenever \(\det(a,b)\) is a unit, with the
map \(q_A:\mathcal U(A^2)\to A^2\), \([a]\mapsto a\). A \emph{unit-equivariant triangle symmetry} is a bijection \(F\) of the
primitive vectors with \(F(ua)=uF(a)\) for units \(u\), such that \(F\) and \(F^{-1}\) preserve basis triangles.

\begin{theorem}[\IV, Theorems~\vn{bt:thm-basis-envelope} and~\vn{bt:thm-basis-symmetries}, p.~\vp{bt:thm-basis-envelope}; first posted as \hex{2612.00481v1}, Theorems~A and~B]
\label{thm:basis-envelope}
Suppose that \(A\) is additively generated by its units. Then
\[
 \Phi_A:\mathcal U(A^2)\xrightarrow{\ \sim\ }\bigoplus_{c\in\mathcal C(A)}A^2,\qquad [a]\longmapsto a \text{ in the summand of the component of } a,
\]
is an isomorphism, under which \(q_A\) is the sum of the coordinates. Hence \(q_A\) is always surjective, it is an isomorphism
exactly when \(\mathcal B(A)\) is connected, and \(\ker q_A\cong\bigoplus_{c\ne c_0}A^2\). Every unit-equivariant triangle
symmetry is \(a\mapsto L_ca\) on each component \(c\), for unique \(L_c\in\GL_2(A)\) such that \(c\mapsto L_c(c)\) permutes
\(\mathcal C(A)\); the stabilizer in \(\GL_2(A)\) of the component of \(e_1\) is \(\operatorname{GE}_2(A)\), the group of all symmetries is
\(\operatorname{GE}_2(A)^{\mathcal C(A)}\rtimes\operatorname{Sym}(\mathcal C(A))\), and all symmetries are \(A\)-linear exactly
when \(\mathcal B(A)\) is connected, that is, when \(\operatorname{GE}_2(A)=\GL_2(A)\).
\end{theorem}

\begin{proof}[Proof of the presentation]
Every primitive \(a\) lies in a basis: if \(ra_1+sa_2=1\), then \(\det(a,(-s,r)^t)=1\). Every relation involves vectors of one
component: \((a,b)\) a basis makes \(a\), \(b\), \(a+b\) adjacent, and \(-a\) is joined to \(a\) through \(b\) and \(a+b\), since
\((a+b,-a)\) is a basis. So \(\mathcal U(A^2)=\bigoplus_c\mathcal U_c\), with \(\mathcal U_c\) generated by the \([a]\), \(a\in c\),
and it suffices to show that \(q_c:\mathcal U_c\to A^2\) is an isomorphism.

Fix a basis \((e,f)\) in \(c\) and put \(\alpha_e(t)=[f+te]-[f]\) for \(t\in A\). For a unit \(v\), \((f+te,ve)\) is a basis, so
\([f+(t+v)e]=[f+te]+[ve]\), that is \(\alpha_e(t+v)=\alpha_e(t)+[ve]\). As every element is a sum of units,
\(\alpha_e\) is additive and \(\alpha_e(v)=[ve]\) for units; the same computation in the basis \((e,uf)\) shows that \(\alpha_e\)
does not depend on \(f\), and gives \([te+uf]=\alpha_e(t)+\alpha_f(u)\) for units \(u\). Put
\[
 T_{e,f}:A^2\longrightarrow\mathcal U_c,\qquad se+tf\longmapsto \alpha_e(s)+\alpha_f(t),
\]
an additive map with \(q_cT_{e,f}=\mathrm{id}\). Two bases sharing a vector give the same map, since the unit multiples of the
shared vector and of the two others generate \(A^2\) additively and the two maps agree on them; along a path in the component
all these maps therefore agree, and \(T(a)=T_{a,b}(a)=\alpha_a(1)=[a]\) for every \(a\in c\). So \(T\) is onto \(\mathcal U_c\),
and with \(q_cT=\mathrm{id}\) it is an isomorphism inverse to \(q_c\).
\end{proof}

For the symmetries, an additive extension of \(F\) on each component exists by the presentation, it is \(A\)-linear because it
commutes with units and every element is a sum of units, and the component and stabilizer statements are those of Blunck and
Havlicek \cite[Theorem~3.2, pp.~3--4; \S4]{BlunckHavlicek2001}, transported by the equivariant bijection between components of
primitive vectors and of the projective line (\IV, p.~\vp{bt:thm-basis-symmetries}).

\paragraph{The answer to Grothendieck's question, and where it fails.} The presentation is exact exactly when the basis graph
is connected. This holds for fields, for \(\Z\) and for \(\Z/n\), where \(q\) is an isomorphism with inverse
\((a,b)^t\mapsto a[e_1]+b[e_2]\) (\IV, Corollary~\vn{bt:cor-basis-arithmetic}, p.~\vp{bt:cor-basis-arithmetic}). It fails for
rings of continuous functions:

\begin{theorem}[\IV, Theorem~\vn{bt:thm-basis-functions}, p.~\vp{bt:thm-basis-functions}; first posted as \hex{2612.00481v1}, Theorem~C]
\label{thm:basis-functions}
Let \(X\) be a nonempty compact Hausdorff space, \(\mathbb K=\R\) or \(\C\), \(d=\dim_\R\mathbb K\), and \(A=C(X,\mathbb K)\). Every
element of \(A\) is a sum of two units, \(a\in A^2\) is primitive exactly when it vanishes nowhere, and \(a\mapsto a/\|a\|\) gives a
bijection \(\mathcal C(A)\cong[X,S^{2d-1}]\) with the unbased homotopy classes. Hence
\(\mathcal U(A^2)\cong\bigoplus_{[X,S^{2d-1}]}A^2\); for \(X=S^{2d-1}\) the components are indexed by the degree and
\(\ker q_A\cong\bigoplus_{k\ne0}A^2\).
\end{theorem}

\begin{proof}
A function \(f\) is \((f+c)+(-c)\) with \(c>\|f\|_\infty\), both units. If \(a\) vanishes nowhere, \(\bar a_1/h,\bar a_2/h\) with
\(h=|a_1|^2+|a_2|^2\) solve the B\'ezout equation. Put \(Jv=(-\bar v_2,\bar v_1)^t\), so that \(\det(z,Jv)=\langle z,v\rangle\) and
\(\det(v,Jv)=|v|^2\); in particular \(a\) and \(\hat a=a/\|a\|\) are both joined to \(J\hat a\). If \(\det(a,b)\) is a unit, \(a(x)\) and \(b(x)\)
are linearly independent at every point, so the straight-line homotopy from \(a\) to \(b\) never vanishes, and adjacent vectors
have homotopic normalizations. Conversely, a homotopy \(H\) between normalized maps is uniformly continuous
in the time variable by compactness; for a partition with \(|H_{t_k}-H_{t_{k+1}}|<1\) and \(w=JH_{t_k}\), one has
\(|\det(H_{t_{k+1}},w)-1|=|\langle H_{t_{k+1}}-H_{t_k},H_{t_k}\rangle|<1\), so \(\det(H_{t_{k+1}},w)\) is a unit and \(H_{t_k}\), \(w\), \(H_{t_{k+1}}\)
is a path in the graph. Finally \([S^{2d-1},S^{2d-1}]\) is indexed by the degree \cite[Corollary~4.25, p.~361]{Hatcher2002}.
\end{proof}

So for \(A=C(S^1,\R)\) Grothendieck's presentation is not exact, and the generation step he marked for checking fails: the rotation
matrix \(R(\theta)\) lies in \(\SL_2(A)\) but not in \(\operatorname{GE}_2(A)\), the stabilizer of the component of \(e_1\), because
its first column has winding number one; in particular it is not a product of elementary matrices, although every element of
\(A\) is a sum of two units (\IV, Example~\vn{bt:ex-basis-rotation}, p.~\vp{bt:ex-basis-rotation}). The unrestricted assertion on
scan~84 about additive automorphisms fails as well, since an additive automorphism of the plane need not preserve basis
triangles: over \(\mathbb F_4=\mathbb F_2(\alpha)\), \(\alpha^2+\alpha+1=0\),
the map \(T(u,v)=(u,v+u^2)\) is an additive involution of \(\mathbb F_4^2\), and \(a=(1,1)^t\), \(b=(\alpha,\alpha^2)^t\) form a
basis since \(\det(a,b)=\alpha^2-\alpha=1\), but \(T(a)=(1,0)^t\) and \(T(b)=(\alpha,0)^t\) are dependent
(\IV, Example~\vn{bt:ex-basis-f4-additive}, p.~\vp{bt:ex-basis-f4-additive}).

\paragraph{The fixed-vector lemma.} On scan~77 of cote~79 Grothendieck states a lemma in which a symmetry fixing a basis must
fix a whole class of vectors, with the condition on the coefficients taken in the ambient ring \cite{GrothCote79}. Book~IV proves
it in that form, with no hypothesis of generation by units.

\begin{theorem}[Grothendieck's fixed-vector lemma; \IV, Lemma~\vn{bt:lem-groth-prime-image-fixed}, p.~\vp{bt:lem-groth-prime-image-fixed}]
\label{thm:fixed-vector}
Let \(\Lambda\) be a nonzero commutative ring, \(M\) free of rank two with basis \((x,y)\), \(e=x\wedge y\), \(i=\{e,-e\}\), and
\(R\) the image of \(\Z\to\Lambda\). Let \(V\) be the set of vectors that belong to some basis, and \(\mathcal F_i\) the set of
three-element subsets \(\{v,w,z\}\subset V\) with \(v+w+z=0\) and \(v\wedge w\in i\). Every permutation \(u\) of \(V\) with
\(u(\mathcal F_i)=\mathcal F_i\), \(u(-v)=-u(v)\), \(u(x)=x\) and \(u(y)=y\) fixes every \(ax+by\) with \(a,b\in R\) and
\(a\Lambda+b\Lambda=\Lambda\).
\end{theorem}

\begin{proof}
\emph{Step~1: faces.} The wedge identifies \(\bigwedge^2M\) with \(\Lambda e\), and \(e\ne0\). Call \((p,q)\) admissible if
\(p\wedge q\in i\); then \(\{p,q,-p-q\}\in\mathcal F_i\), its three members are distinct, and every ordered pair of distinct members
of a face in \(\mathcal F_i\) is admissible, because the three ordered wedges of a face of sum zero agree up to sign. Hence
\((u(p),u(q))\) is admissible and \(u(-p-q)=-u(p)-u(q)\). No division by two is used, so this holds also when \(e=-e\).

\emph{Step~2: equivariance.} Let \(\SL_2(\Z)\) act on pairs on the right, \((p,q)\left(\begin{smallmatrix}a&b\\c&d\end{smallmatrix}\right)=(ap+cq,bp+dq)\).
For \(T_0=\left(\begin{smallmatrix}0&1\\1&0\end{smallmatrix}\right)\), \(T_\infty=\left(\begin{smallmatrix}1&0\\0&-1\end{smallmatrix}\right)\)
and \(T_1=\left(\begin{smallmatrix}1&-1\\0&-1\end{smallmatrix}\right)\) one has \(rT_0=(q,p)\), \(rT_\infty=(p,-q)\),
\(rT_1=(p,-p-q)\), and Step~1 with \(u(-v)=-u(v)\) gives \(u(rT_j)=u(r)T_j\). These three matrices generate \(\GL_2(\Z)\)
(\IV, Proposition~\vn{bt:prop-prime-image-reflections}, p.~\vp{bt:prop-prime-image-reflections}), so \(u(rA)=u(r)A\) for every
admissible pair \(r\) and every \(A\in\SL_2(\Z)\). As \((x,y)\) is fixed, so is every pair \((x,y)A\).

\emph{Step~3: the target.} Let \(a=\eta(A)\), \(b=\eta(B)\) for integers \(A,B\), and \(d=\gcd(A,B)\), which is positive because
\(a\Lambda+b\Lambda=\Lambda\ne0\). By B\'ezout, \(a\Lambda+b\Lambda=\eta(d)\Lambda\), so \(\delta=\eta(d)\) is a unit. Write
\(A=dA_0\), \(B=dB_0\), choose \(A_0s+B_0t=1\), and put \((p,q)=(x,y)\left(\begin{smallmatrix}A_0&-t\\B_0&s\end{smallmatrix}\right)\).
By Step~2, \(u(p)=p\) and \(u(q)=q\). The target is \(v=ax+by=\delta p\); put \(w=\delta^{-1}q\), so \(v\wedge w=e\), and
\(V_0=u(v)\), \(W_0=u(w)\).

\emph{Step~4: cancelling the unit.} Apply Step~2 to the admissible pair \((v,w)\) with the matrices
\(\left(\begin{smallmatrix}1&0\\d&1\end{smallmatrix}\right)\) and \(\left(\begin{smallmatrix}d+1&1\\d&1\end{smallmatrix}\right)\):
\[
 u(v+dw)=V_0+dW_0,\qquad u((d+1)v+dw)=(d+1)V_0+dW_0 .
\]
But \(v+dw=\delta p+q\) and \((d+1)v+dw=\delta(\delta+1)p+q\) are first vectors of \((p,q)\left(\begin{smallmatrix}m&-1\\1&0\end{smallmatrix}\right)\)
with \(m=d\) and \(m=d(d+1)\), hence fixed by Step~2. Subtracting the two equations gives \(\delta V_0=\delta^2p\), and multiplying by
\(\delta^{-1}\) gives \(u(v)=V_0=\delta p=v\).
\end{proof}

Only the unit \(\delta\) is cancelled, so the argument is uniform in the characteristic and allows zero divisors. Over \(\Z\)
the condition says \(\gcd(A,B)=1\); over a ring of characteristic zero such as \(\QQ\) it says only that \(\gcd(A,B)\) is invertible,
so the conclusion reaches vectors outside the \(\SL_2(\Z)\)-orbit of \(x\) (\IV, Proposition~\vn{bt:prop-prime-image-orbits},
p.~\vp{bt:prop-prime-image-orbits}). This is the strength of Grothendieck's formulation, and the rescaling in Steps~3--4 is what it
needs.
\section{Regular figures over rings}\label{sec:regular}

\paragraph{The question.} In the dossier \emph{Polygones r\'eguliers et polyn\^omes cyclotomiques} (cote~78) Grothendieck
writes the regular polygon over an arbitrary ring through one rotation of an affine frame, with recursive polynomials in its
parameter (scans~109--117), states a closure criterion over every ring (scan~113), and asks on scans~47--49 over which arithmetic
bases regular polygons exist \cite{GrothCote78}. In cote~70 he asks whether the formal description of a regular affine
configuration by its reflections agrees with the geometric one: for a base flag \(\phi\) with rank changes \(s_i\), a set \(H\) of
ranks, \(P_H=\langle s_i:i\notin H\rangle\) and \(K_H\) the stabilizer of \(\phi|_H\), is \(G/P_H\to G/K_H\) bijective? (These are the
maps~(26) of scan~118; the question is at the top of scan~119 \cite{GrothCote70}.) The \emph{Esquisse} places these figures over arbitrary
coefficient rings \cite[\S4, p.~21]{GrothendieckEsquisse1997}.

\paragraph{Polygons over a ring.} Fix the affine frame \((0,0),(1,0),(0,1)\) and the rotation
\[
 u_\alpha(x,y)=(1-y+\alpha x,\;x),
\]
whose linear part has trace \(\alpha\) and determinant one. For \(n\ge3\) let \(\mathcal P_n(A)\) be the set of \(\alpha\in A\) with
\(u_\alpha^n=\mathrm{id}\) over \(A\) such that \(u_\alpha\) has exact order \(n\) after every homomorphism from \(A\) to an
algebraically closed field: a faithful regular \(n\)-gon with a chosen frame. In \(\Z[U]\) put \(S_{-1}=0\), \(S_0=1\),
\(S_{j+1}=US_j-S_{j-1}\), and \(F_{2j}=S_{j-1}\), \(F_{2j+1}=S_j+S_{j-1}\); let \(\Psi_n\) be the polynomial with
\(\Phi_n(T)=T^{\varphi(n)/2}\Psi_n(T+T^{-1})\) for the cyclotomic polynomial \(\Phi_n\) \cite[\S1, eq.~(1)]{Tangsupphathawat2018}.

\begin{theorem}[\IV, Theorem~\vn{rf:thm-period-rings}, p.~\vp{rf:thm-period-rings}]
\label{thm:period-rings}
For every \(n\ge3\) the functor \(\mathcal P_n\) is represented by the open subscheme of \(\Spec\Z[U]/(F_n)\) where
\(g_n=\prod_{d\mid n,\,d<n}F_d(U)\) is invertible. It is affine, with coordinate ring
\[
 B_n=\begin{cases}
 \Z[U]/(\Psi_p), & n=p \text{ an odd prime},\\
 \Z[1/2,U]/(\Psi_{2p}), & n=2p,\ p \text{ an odd prime},\\
 \Z,\ U=0, & n=4,\\
 \Z[1/n,U]/(\Psi_n), & \text{all other } n\ge3,
 \end{cases}
\]
naturally for all commutative rings, nonreduced ones included. For odd primes \(p\),
\(B_p\otimes\mathbb F_p\cong\mathbb F_p[U]/((U-2)^{(p-1)/2})\) and \(B_{2p}\otimes\mathbb F_p\cong\mathbb F_p[U]/((U+2)^{(p-1)/2})\),
nonreduced for \(p\ge5\); for \(n=4\) the fibre in characteristic two is \(\Spec\mathbb F_2\), with a rotation of exact order four;
all other fibres at primes dividing \(n\) are empty.
\end{theorem}

For example \(B_3=\Z\) (\(U=-1\)), \(B_4=\Z\), \(B_5=\Z[U]/(U^2+U-1)\), \(B_6=\Z[1/2]\) (\(U=1\)), and
\(B_5\otimes\mathbb F_5=\mathbb F_5[\varepsilon]/(\varepsilon^2)\) with \(U=2+\varepsilon\) (\IV,
Example~\vn{rf:ex-period-small-rings}, p.~\vp{rf:ex-period-small-rings}). The representing ring is also established in
\hex{2612.00011v3}.

\begin{proof}
\emph{Step~1: closure (\IV, Lemma~\vn{rf:lem-period-closure}, p.~\vp{rf:lem-period-closure}).} For every ring \(A\), every
\(\alpha\in A\) and every \(d\ge1\), \(u_\alpha^d=\mathrm{id}\) if and only if \(F_d(\alpha)=0\). This is Grothendieck's closure
criterion (cote~78, scan~113), proved in full by Hua \cite[Th\'eor\`eme~42.1, p.~209]{Hua2026}. In \(\Z[U]\), the affine matrix
\(M\) of \(u_U\) has linear block \(L^d=\left(\begin{smallmatrix}S_d&-S_{d-1}\\ S_{d-1}&-S_{d-2}\end{smallmatrix}\right)\) and
translation column \((A_d,B_d)\) with \(A_d=\sum_{j<d}S_j\), \(B_d=\sum_{j<d-1}S_j\). With \(m=\lfloor d/2\rfloor\), these factor
as \(A_d=F_d(S_m+S_{m-1})\), \(B_d=F_d(S_{m-1}+S_{m-2})\) for even \(d\) and \(A_d=F_dS_m\), \(B_d=F_dS_{m-1}\) for odd \(d\), and
the linear entries of \(L^d-I\) are multiples of \(F_d\) as well; conversely the Cassini identity
\(S_mS_{m-2}-S_{m-1}^2=-1\) gives \(A_dS_{m-2}-B_dS_{m-1}=-F_d\). So the entries of \(M^d-I\) generate exactly the ideal
\((F_d)\) of \(\Z[U]\); specialize \(U\mapsto\alpha\). (The B\'ezout coefficient written on scan~114 needs a correction, which
Hua's Contre-exemple~42.2 identifies at \(n=4\) \cite[p.~210]{Hua2026}; \IV, Correction~\vn{rf:sf-bezout-coefficient},
p.~\vp{rf:sf-bezout-coefficient}.)

\emph{Step~2: factorization.} The ring of invariants of \(T\mapsto T^{-1}\) in \(\Z[T,T^{-1}]\) is \(\Z[T+T^{-1}]\), so
\(\Psi_n\) is a monic integer polynomial of degree \(\varphi(n)/2\); and from
\(T^mF_{2m+1}(T+T^{-1})=(T^{2m+1}-1)/(T-1)\) and \(T^{m-1}F_{2m}(T+T^{-1})=(T^{2m}-1)/(T^2-1)\) one gets
\(F_n=\prod_{d\mid n,\,d\ge3}\Psi_d\) (\IV, Proposition~\vn{rf:prop-period-factorization}, p.~\vp{rf:prop-period-factorization}).

\emph{Step~3: the open condition.} An element of a ring that is nonzero at every geometric point is a unit, so \(\mathcal P_n\)
is represented by \((\Z[U]/(F_n))[1/g_n]\); the factors \(\Psi_d\), \(d<n\), divide \(g_n\), so this ring is
\(R_n[1/g_n]\) with \(R_n=\Z[U]/(\Psi_n)\).

\emph{Step~4: orders in positive characteristic (\IV, Proposition~\vn{rf:prop-period-affine-orders},
p.~\vp{rf:prop-period-affine-orders}).} Write \(n=p^rm\) with \(p\nmid m\). Modulo \(p\),
\(\Phi_n\equiv\Phi_m^{p^{r-1}(p-1)}\), so a root of \(\Psi_n\) in an algebraically closed field of characteristic \(p\) gives a
rotation of exact order \(m\) when \(m>2\). When \(m=1\) and \(p\) is odd, \(\alpha=2\) and \(u_\alpha\) is unipotent of order \(p\);
when \(m=2\) and \(p\) is odd, \(\alpha=-2\) and the order is \(2p\); when \(m=1\) and \(p=2\), \(\alpha=0\) and the order is four.

\emph{Step~5.} By Step~4, \(g_n\) is invertible on \(\Spec R_n\) exactly where \(N_n\) is, with \(N_n=1\) for \(n\) an odd prime or
\(4\), \(N_n=2\) for \(n=2p\), and \(N_n=n\) otherwise; two open subschemes with the same points are equal, nilpotents included,
so \(R_n[1/g_n]=\Z[1/N_n,U]/(\Psi_n)\). Finally \(\Phi_p\equiv(T-1)^{p-1}\) and \(\Phi_{2p}\equiv(T+1)^{p-1}\) modulo \(p\), and
\(T^e(T+T^{-1}\mp2)^e=(T\mp1)^{p-1}\) with \(e=(p-1)/2\), so \(\Psi_p\equiv(U-2)^e\) and \(\Psi_{2p}\equiv(U+2)^e\) as
polynomials, which gives the fibres.
\end{proof}

\paragraph{Grothendieck's bijectivity question.} A \emph{weak regular affine configuration} over a ring \(R\) consists of
finite sets \(V,E,F\) of points, lines and planes of \(\mathbb A^d_R\), with \(G\) its group of affine automorphisms preserving
them: the points span, each selected line contains two selected
points and lies in two selected planes, between an incident point and plane lie exactly two selected lines, partial flags extend,
the flag graph is connected, the affine automorphisms preserving the three sets act transitively on full flags, and all of this
persists after every nonzero base change (\IV, Definition~\vn{rf:def-poly-weak}, p.~\vp{rf:def-poly-weak}). By the classical
residue criterion (\IV, Proposition~\vn{rf:prop-poly-residue}, p.~\vp{rf:prop-poly-residue};
\cite[Theorems~3.1--3.3, pp.~7--8]{Vince1983}), its fibre over a partial flag is the set of connected components of the flag
residue, so it is bijective exactly when the residues are connected. The answer is no:

\begin{theorem}[\IV, Theorem~\vn{rf:thm-poly-five}, p.~\vp{rf:thm-poly-five}; first posted as \hex{2612.00011v1}]
\label{thm:poly-five}
Over \(\mathbb F_5\) let \(s_0(x,y,z)=(1-x+y+z,y,z)\), \(s_1(x,y,z)=(y,x,z)\), \(s_2(x,y,z)=(x,z,y)\), and take the orbits of
the origin, the \(x\)-axis and the plane \(z=0\) under the group \(G\) they generate. Over every nonzero \(\mathbb F_5\)-algebra this
is a weak regular affine configuration with \(|V|=25\), \(|E|=75\), \(|F|=25\) and \(|G|=300\), and \(G\) is regular on its 300
full flags. The stabilizer of the origin has order \(12\), while \(\langle s_1,s_2\rangle\) has order \(6\), so the map in
Grothendieck's question has fibres of two elements; every vertex residue is the disjoint union of two six-cycles.
\end{theorem}

\begin{proof}[Sketch of the proof]
In the coordinates \(u=x-y\), \(v=y-z\), \(w=x+y+z\) (determinant \(3\), a unit), let \(N(u,v)=u^2+uv+v^2\), anisotropic over
\(\mathbb F_5\) because \(-3=2\) is not a square. The vertex orbit is the paraboloid \(\{(u,v,N(u,v))\}\), with 25 points; the
generators become \((u,v,w)\mapsto(1-u-v,v,w+1-2u-v)\), \((-u,u+v,w)\), \((u+v,-v,w)\). The element \(s_0s_1s_2\) acts on \((u,v)\)
as \((1+v,u)\); its square translates by \((1,1)\) and its conjugate by \(s_1\) by \((-1,2)\), so \(G\) contains all 25 lifted
translations \((p,w)\mapsto(p+c,\,w+B(c,p)+N(c))\), \(B\) the polar form of \(N\), and \(G\cong\mathbb F_5^2\rtimes O(N)\) with
\(|O(N)|=12\). The lines are the pairs whose projected difference has norm one (75 of them), and the planes are
\(w=B(c,p)+1-N(c)\), \(c\in\mathbb F_5^2\), each meeting the paraboloid in the hexagon \(c+D\), where \(D\) is the set of six vectors of
norm one. At the origin, the edges are indexed by \(d\in D\), the planes by \(c\in D\), and \(d\) lies in \(c\) exactly when
\(N(c-d)=1\): this bipartite graph is the double cover of a six-cycle, two disjoint six-cycles. The stabilizer of the origin is
\(O(N)\), of order \(12\), whereas \(\langle s_1,s_2\rangle\cong\mathfrak S_3\) (\IV, pp.~\vp{rf:thm-poly-five}--\vp{rf:prop-poly-residue}).
\end{proof}

All these counts were recomputed by an independent program. Book~IV also gives a configuration with 78 vertices, 546 edges and
364 triangles, realized over every nonzero ring as the coordinate points of \(\{\sum_vt_v=1\}\subset\mathbb A^{78}\), with group
of order 2184 regular on flags, vertex stabilizer of order 28 against a rank-change subgroup of order 14, and residues two
fourteen-cycles (\IV, Theorem~\vn{rf:thm-poly-seventyeight}, p.~\vp{rf:thm-poly-seventyeight}; first posted as
\hex{2612.00011v1}). The classical repair is the connectedness of every flag residue, as in Vince's theory, whose Fig.~2 has
disconnected residues \cite{Vince1983}. With connected residues, the nine regular polyhedra have integral models over \(\Z\) or
\(\Z[t]/(t^2+t-1)\) that remain regular configurations, with the same counts and group, after every nonzero base change
(\IV, Theorem~\vn{rf:thm-poly-integral}, p.~\vp{rf:thm-poly-integral}).

\paragraph{Integral existence.} A \emph{regular cyclic vertex system of degree \(n\)} over a base is a finite \'etale group
scheme \(C\) with cyclic geometric fibres of order \(n\), a finite \'etale \(C\)-torsor \(S\) embedded in an affine plane bundle so
that every geometric fibre spans the plane, with the \(C\)-action and, after an \'etale base change choosing a vertex, the
inversion extending to affine automorphisms; neither \(C\) nor \(S\) need split (\IV, p.~\vp{rf:thm-ring-integral-descent}).

\begin{theorem}[\IV, Theorem~\vn{rf:thm-ring-integral-descent}, p.~\vp{rf:thm-ring-integral-descent}]
\label{thm:integral-descent}
Let \(n\ge3\). Over \(\Z_p\) a regular cyclic vertex system of degree \(n\) exists if and only if \(p\nmid n\) or
\((p,n)\in\{(2,4),(3,3),(3,6)\}\). Over \(\Z[1/M]\) one exists if and only if \(n\in\{3,4\}\), or \(n=6\) and \(2\mid M\), or every
prime divisor of \(n\) divides \(M\). So over \(\Z\) the degrees are exactly \(3\) and \(4\), over \(\Z[1/2]\) exactly \(3\), \(6\) and
\(2^a\) with \(a\ge2\), and over \(\QQ\) all \(n\ge3\). Finite flat versions exist over \(\Z\) for every \(n\).
\end{theorem}

\begin{proof}[The mechanism]
Over a field of characteristic zero, the Galois action on a rotation generator is \(\varepsilon\chi_n\), with \(\chi_n\) the
cyclotomic character and \(\varepsilon\) a sign character, since a reflection exchanges the two eigencharacters
\(\zeta^{\pm r}\). Over \(\Z_p\) a finite \'etale group scheme becomes constant after an unramified extension \cite[Tag~04GK]{Stacks},
so the image of inertia in \((\Z/n)^\times\) must lie in \(\{\pm1\}\). Write \(n=p^am\) with \(a\ge1\) and \(p\nmid m\). Inertia acts
trivially on the \(m\)-th roots of unity and through all of \((\Z/p^a)^\times\) on the \(p\)-primary ones (Eisenstein's criterion for
\(\Phi_{p^a}(1+T)\)), so its image is the set of classes that are \(1\) modulo \(m\); this lies in \(\{\pm1\}\) only for \(p=3\),
\(a=1\), \(m\mid2\) (\(n=3,6\)), for \(p=2\), \(a=2\), \(m=1\) (\(n=4\)), and for \(p=2\), \(a=1\). The last case, \(n=2m\) with odd
\(m\ge3\), is excluded by reduction modulo two: the eigenvalues \(\zeta_{2m}^{\pm r}\) become distinct primitive \(m\)-th roots of unity,
so the reduced rotation has order \(m\), while it must cycle \(2m\) distinct vertices (\IV, Lemma~\vn{rf:lem-ring-wild-descent}, p.~\vp{rf:lem-ring-wild-descent}). Explicit systems exist: the triangle
\(\{(0,0),(1,0),(0,1)\}\) and the square \(\{(0,0),(1,0),(1,1),(0,1)\}\) over \(\Z\), and the hexagon of unit vectors of the hexagonal
lattice over \(\Z[1/2]\); the finite flat versions are Grothendieck's orbits of \(\mu_n\) on \(xy=1\) (cote~78, scan~48;
\IV, Proposition~\vn{rf:prop-ring-finite-flat-polygons}, p.~\vp{rf:prop-ring-finite-flat-polygons}).
\end{proof}
\section{Simultaneous triangulations}\label{sec:tri}

\paragraph{The question.} On scans~130--144 of cote~79 Grothendieck lists conditions To\,1--To\,8 for a family of
triangulations on one vertex set, permuted by a group of ``homotheties'' that change one endpoint of every edge, with a
nontriviality condition in the margin of scan~132. Book~IV verifies them one by one for its family: connected closed surfaces
with cyclic links (To\,1), a clique condition (To\,2), the homotheties as the full group of strict homotheties and as the centre
of the family's group (To\,3, To\,4), a common valence (To\,5), displaced link steps (To\,6), an isomorphism of the homothety
group with \((\Z/12)^\times/\{\pm1\}\) (To\,7), and flag regularity with orientability (To\,8). On scans~184--189 he computes that a homothety moves each vertex to distance three, and on scans~248--249
he asks about products of the corresponding subgroups \cite{GrothCote79}. Book~IV constructs such a family over the principal
Farey map of level twelve and determines everything about it; the family was first posted as \hex{2612.00009v2}.

\paragraph{The construction} (\IV, Definition~\vn{def:tri-family}, p.~\vp{def:tri-family}). Fix \(m\ge1\) with \(\gcd(m,6)=1\).
Let \(P\) be the set of primitive columns \((c,d)^t\) over \(\Z/12\) up to sign (48 classes), \(V_m=(\Z/m)^2\) and \(S_m=V_m\times P\).
With \(A=\left(\begin{smallmatrix}1&-1\\1&0\end{smallmatrix}\right)\), \(B=\left(\begin{smallmatrix}1&-1\\0&-1\end{smallmatrix}\right)\),
\(X=\left(\begin{smallmatrix}0&-1\\1&0\end{smallmatrix}\right)\), \(U=\left(\begin{smallmatrix}1&1\\0&1\end{smallmatrix}\right)\) and
\(e_1=(1,0)^t\), define permutations of \(S_m\):
\[
 \begin{gathered}
 x(u,[v])=(e_1-u,[Xv]),\qquad r(u,[v])=(A^5u,[Uv]),\\
 \lambda(u,[v])=(u,[5v]),\qquad f(u,[(c,d)^t])=(Bu,[(5c,d)^t]),
 \end{gathered}
\]
and \(\theta(u,[(c,d)^t])=(Bu,[(c,-d)^t])\). Let \(s=(0,[e_1])\), \(H_m=\langle x,r\rangle\), let \(E_0\) be the \(H_m\)-orbit of the
edge \(\{s,xs\}\), let \(E_1\) join \(p\) and \(q\) when \(E_0\) joins \(p\) and \(\lambda q\), and let \(K_i(m)\) be the complex with
edges \(E_i\) and all graph triangles as faces.

\begin{theorem}[\IV, Theorems~\vn{thm:tri-surfaces}--\vn{thm:tri-kernel}, p.~\vp{thm:tri-surfaces}; first posted as \hex{2612.00009v2}]
\label{thm:tri}
For every permitted \(m\):
\begin{enumerate}[leftmargin=2em]
\item \(K_0(m)\) and \(K_1(m)\) are connected orientable closed simplicial surfaces with twelve-cycle links and disjoint edge
sets and face sets, each with \(48m^2\) vertices, \(288m^2\) edges, \(192m^2\) triangles and genus \(24m^2+1\). The group \(H_m\) has
order \(576m^2\), is regular on directed edges and satisfies \(x^2=(xr)^3=1\); the full automorphism group of each surface is
\(\langle H_m,\theta\rangle\), of order \(1152m^2\), regular on flags. The centralizer of \(H_m\) is \(T=\{1,\lambda\}\). The involution
\(f\) exchanges the two surfaces. For every vertex \(p\), the neighbours of \(p\) in \(K_0(m)\) are the neighbours of \(\lambda p\) in
\(K_1(m)\), and in a common indexing by \(\Z/12\) the two links have steps \(\pm1\) and \(\pm5\); \(\lambda\mapsto[5]\) is an isomorphism
\(T\cong(\Z/12)^\times/\{\pm1\}\).
\item The map \(\rho_m:\mathrm{PSL}_2(\Z)\to H_m\), \(X\mapsto x\), \(U\mapsto r\), is surjective, and
\(\ker\rho_m=\Gamma(12)\cap\Gamma'(m)\), where \(\Gamma'(m)\) is the inverse image of \(m\Z^2\) under
\(\Gamma'\to\Gamma'/\Gamma''\cong\Z^2\), the projective genus-one isogeny subgroup of Babei, Fiori and Franc
\cite[\S3.2.2]{BabeiFioriFranc2023}. The kernel has geometric level \(12\) and is a congruence subgroup exactly when \(m=1\).
\item For \(d\mid m\), reduction of the first coordinate is a connected regular unramified covering \(K_i(m)\to K_i(d)\) of degree
\((m/d)^2\) with deck group \((d\Z/m)^2\), and \(K_0(1)\) is the principal Farey triangulation of level twelve.
\end{enumerate}
\end{theorem}

\begin{proof}[Outline of the proof]
\emph{Level twelve} (\IV, Lemma~\vn{lem:tri-level12}, p.~\vp{lem:tri-level12}). \(Q=\SL_2(\Z/12)/\{\pm I\}\) has order \(576\), by
the Chinese remainder theorem from \(\SL_2(\Z/4)\) and \(\SL_2(\mathbb F_3)\), and acts faithfully and transitively on the 48 classes
of \(P\), with the stabilizer of \([e_1]\) generated by \(U\), of order \(12\). A character \(\psi:Q\to\Z/6\) with \(\psi(X)=3\),
\(\psi(U)=5\) identifies \(\Gamma'\) as the kernel of \(\mathrm{PSL}_2(\Z)\to\Z/6\), so \(\Gamma(12)\subset\Gamma'\).

\emph{The affine part} (\IV, Lemma~\vn{lem:tri-affine}, p.~\vp{lem:tri-affine}). The assignment \(X\mapsto(e_1,3)\), \(U\mapsto(0,5)\)
into \(\Z^2\rtimes\Z/6\), with the generator acting by \(A\), respects \(X^2=(XU)^3=1\) and is onto with kernel \(\Gamma''\); as
\(\Gamma'\) is free of rank two, \(\Gamma'/\Gamma''\cong\Z^2\). The image of \(\Gamma(12)\) contains \(96\Z^2\), and \(\gcd(m,96)=1\), so
\(H_m=V_m\rtimes_\psi Q\), of order \(576m^2\), with kernel \(\Gamma(12)\cap\Gamma'(m)\).

\emph{The surface} (\IV, Lemma~\vn{lem:tri-star}, p.~\vp{lem:tri-star}). The neighbours of \(s\) are \(n_k=r^kxs=(A^{5k}e_1,[(k,1)^t])\),
\(k\in\Z/12\), and \(n_i,n_j\) are adjacent exactly when \(j-i=\pm1\); so the link is a twelve-cycle and every edge lies in two
triangles, which gives the counts and \(\chi=-48m^2\). An automorphism of a connected closed surface fixing a flag is the identity,
so \(|\mathrm{Aut}|\le6|F_0|=1152m^2\), attained by \(\langle H_m,\theta\rangle\). A permutation commuting with \(H_m\) is fixed by
\(\langle r\rangle\) on the image of \(s\), which forces it to be \(1\) or \(\lambda\); \(\lambda\) has no fixed vertex, because
\([5v]=[v]\) would force \(4v=0\) or \(6v=0\), contradicting primitivity.

\emph{Congruence.} All cusp widths equal the order \(12\) of \(r\). By Wohlfahrt's theorem \cite[Theorem~2.3, p.~1352]{Hsu1996} a
congruence subgroup of geometric level \(12\) contains \(\Gamma(12)\); the kernel lies in \(\Gamma(12)\), so it is congruence only if
it equals \(\Gamma(12)\), that is, \(576m^2=576\).
\end{proof}

The centralizer of the principal base \(m=1\) is also computed by Hua \cite[Th\'eor\`eme~59.1(2)--(4), p.~297]{Hua2026}, and the
polygon-power action with its independence of the vertex is his \cite[Th\'eor\`emes~59.6--59.7, pp.~304--306]{Hua2026}.

\paragraph{Grothendieck's distance, conditions and products.} For every \(m\) and every vertex \(p\), the distance from \(p\) to
\(\lambda p\) is three in both surfaces, as Grothendieck computed (\IV, Corollary~\vn{cor:tri-displacement},
p.~\vp{cor:tri-displacement}): it is not one, as the neighbour sets of \(s\) and \(\lambda s\) are disjoint, and the word
\(XU^5XU^5X\), whose first column is \(5e_1\), gives the path \(s,\ xs,\ xr^5xs,\ xr^5xr^5xs=\lambda s\). The family satisfies all of
To\,1--To\,8 and the marginal nontriviality condition, since \(|T|=|\{K_0,K_1\}|=2\) (\IV, Proposition~\vn{prop:tri-actions},
p.~\vp{prop:tri-actions}). For the subgroups \(U_0=\langle r\rangle\), \(U_1=xU_0x^{-1}\), \(T\) and \(N=\langle\lambda,x\rangle\), of
orders \(12,12,2,4\), one has \(U_0\cap U_1=1\), multiplication \(U_0\times T\times U_1\to H_m\) is injective with image of size
\(288\), and \(U_0(N\setminus T)U_1=U_0Tx\) has \(24\) elements; this answers the product question of scans~248--249 (\IV,
Theorem~\vn{thm:tri-arithmetic} and Proposition~\vn{prop:tri-products}, pp.~\vp{thm:tri-arithmetic}--\vp{prop:tri-products}).

The counts, the twelve-cycle links, the disjointness of the two surfaces, the order of \(H_m\), the stabilizer \(\langle r\rangle\),
the relations \(x^2=(xr)^3=1\), the exchange by \(f\) and the distance three were recomputed by an independent program for \(m=1\)
(genus \(25\)) and \(m=5\) (genus \(601\)). Book~IV also proves that, over \(\Z\) and \(\Z/n\), Grothendieck's presentation of
Section~\ref{sec:basis} is exact, by Euclidean descent (\IV, Theorem~\vn{thm:tri-envelope}, p.~\vp{thm:tri-envelope}), and gives a
fully marked regular surface of genus fourteen over \(\mathrm{PSL}_2(\mathbb F_{13})\), with \(156\) vertices, \(546\) edges and
\(364\) triangles (\IV, Proposition~\vn{prop:tri-genus14}, p.~\vp{prop:tri-genus14}).
\section{Rational points through Belyi maps}\label{sec:mordell}

\paragraph{The setting.} Grothendieck's leaves on spherical maps (cote~81, scans~3 and~5) and the \emph{Esquisse} dossier
(cote~119, scan~18) place Belyi's theorem, that a curve over a number field has a map to \(\mathbb P^1\) branched only over
\(0,1,\infty\) \cite[Theorem~4, p.~255]{ArithBelyi1980}, in a combinatorial programme \cite{GrothCote81,GrothCote119}. Elkies showed
how such a map turns the abc conjecture into Mordell's theorem \cite[pp.~99--105]{ArithElkies1991}, and Surroca did the same for
Siegel's theorem \cite[Theorem~1, \S4]{ArithSurroca2004}. Book~IV carries out both reductions with explicit constants, using the fixed-degree abc inequality of L.~Alp\"oge and an
anonymous collaborator, whose Lean proofs have been public since 14 December 2026 \cite{AlpogeLean}. The steps below rest on their
release, each at the Lean declaration named; none rests on OpenAI's release of 12 December 2026, which proves abc over every
number field in Lean by another route \cite{OpenAIMath2026}.

Let \(K\) be a number field of degree \(r\), \(\Delta_K=r^{-1}\log|\mathrm{disc}\,K|\), \(h\) the absolute logarithmic height, and
for \(x\in K\setminus\{0,1\}\) let \(\mathrm{rad}_K(x)=r^{-1}\sum\log N\mathfrak p\) over the primes at which \(x\) or \(1-x\) has
nonzero order. The input is Alp\"oge's fixed-degree inequality (declaration
\texttt{Arithmetic.FixedDegree.SharpInequalityFixedDegree} in \texttt{AbcInequalityFields.lean} \cite{AlpogeLean}): for every
\(n\ge0\),
\[
 h(x)\le q_n\bigl(\mathrm{rad}_K(x)+\Delta_K\bigr)+C_{r,n},\qquad q_n=\frac{n+2}{n+1},\qquad C_{r,n}=2^{2^{(r+3)!^{160}(n+2)^2}},
\]
with the height normalized as in Mathlib (\IV, p.~\vp{lem:arith-elkies}).

Let \(C/K\) be a smooth projective geometrically connected curve of genus \(g\), \(\beta:C\to\mathbb P^1\) a Belyi map of degree \(d\),
and \(B\) the reduced fibre over \(\{0,1,\infty\}\). Riemann--Hurwitz gives \(\deg B=d+2-2g\) (\IV,
Proposition~\vn{prop:arith-genus}, p.~\vp{prop:arith-genus}). Elkies's construction computes \(A,B_0\ge0\) with
\[
 \mathrm{rad}_K(\beta P)\le\frac{\deg B}{d}\,h(\beta P)+A\sqrt{h(\beta P)}+B_0
\]
for \(P\) outside the three fibres \cite[pp.~102--105]{ArithElkies1991} (\IV, Lemma~\vn{lem:arith-elkies},
p.~\vp{lem:arith-elkies}).

\begin{theorem}[\IV, Theorem~\vn{thm:arith-mordell}, p.~\vp{thm:arith-mordell}]
\label{thm:arith-mordell}
Let \(g\ge2\) and put
\[
 q=\frac{d+2}{d+1},\qquad G=1-q\,\frac{\deg B}{d}=\frac{(d+2)(2g-2)-d}{d(d+1)},\qquad V=q(B_0+\Delta_K)+C_{r,d}.
\]
Then \(G\ge(d+4)/(d(d+1))>0\), and every \(P\in C(K)\) satisfies
\[
 h(\beta P)\le\Bigl(\frac{qA+\sqrt{q^2A^2+4GV}}{2G}\Bigr)^2\le\frac{q^2A^2}{G^2}+\frac{2V}{G}.
\]
There is a terminating algorithm that lists exactly \(C(K)\), and \(\#C(K)\le\operatorname{ack}(11,g+r+5)\).
\end{theorem}

\begin{proof}
Since \(\deg B=d-(2g-2)\), substitution gives the formula for \(G\), and \(2g-2\ge2\) gives its lower bound. For \(P\) outside the
fibres apply the inequality with \(n=d\) to \(x=\beta(P)\) and insert Elkies's comparison: with \(t=\sqrt{h(\beta P)}\),
\[
 t^2\le q\Bigl(\frac{\deg B}{d}t^2+At+B_0+\Delta_K\Bigr)+C_{r,d},\qquad\text{that is}\qquad Gt^2-qAt-V\le0 .
\]
As \(G>0\) and \(V>0\), \(t\) lies below the positive root, which is the first bound; at that root \(Gt^2=qAt+V\), and
\(2qAt\le Gt^2+q^2A^2/G\) gives the second. Points over \(0,1,\infty\) have \(h(\beta P)=0\). By the height--Mahler identity
\(a_e\prod_j\max\{1,|x_j|\}=\exp(e\,h(x))\) for the primitive minimal polynomial of \(x\) \cite[p.~3]{ArithLalin2006}, every
\(x\in K\) with \(h(x)\le T\) is a root of a primitive integer polynomial of degree at most \(r\) with coefficients at most
\(2^r3^{rT}\) (\IV, Lemma~\vn{lem:arith-enumeration}, p.~\vp{lem:arith-enumeration}); enumerating these candidates and solving the
finite fibres of \(\beta\) over them lists \(C(K)\). The bound on \(\#C(K)\) is the declaration \texttt{Count} of
\texttt{UniformMordellCountSharp.lean} \cite{AlpogeLean}, applied to \(C\).
\end{proof}

For an affine curve \(U=C\setminus D\) with \(2g-2+\deg D>0\), presented by a plane model of degree \(\delta\) whose coefficient
heights are at most \(H\), every \(S\)-integral point maps to a pair \((x,y)\) with, for
\(R_S=r^{-1}\sum_{\mathfrak p\in S}\log N\mathfrak p\),
\[
 \max\{h(x),h(y)\}\le\delta^{2^{420}}\bigl(H+R_S+\Delta_K+(1+\log r)^{2^{55}}\bigr),
\]
and all such points are computable. This effective Siegel theorem is the declaration
\texttt{Arithmetic.\allowbreak IntegralPoints.\allowbreak AllDegrees.\allowbreak Siegel} of Alp\"oge's file \texttt{EffectiveMordellSharp.lean}
\cite{AlpogeLean}, whose hypotheses Book~IV checks on an explicit plane model of \(U\) (\IV, Theorem~\vn{thm:arith-siegel}, p.~\vp{thm:arith-siegel}). Surroca's reduction
gives a second bound: for a Belyi map \(\beta\) whose three fibres contain \(D\), the \(S\)-integral points satisfy the bound of
Theorem~\ref{thm:arith-mordell} with \(\deg B\) replaced by \(\deg(B-D)\), Elkies's constants by their integral analogues, and
\(R_{S'}\) added to \(V\) for a computable finite set \(S'\supseteq S\) (\IV, Theorem~\vn{thm:arith-log-belyi},
p.~\vp{thm:arith-log-belyi}). The points of \(C\) where \(\beta\) and \(1-\beta\) are \(S\)-units are
likewise computable, with \(h(\beta P)\le q_n(R_S+\Delta_K)+C_{r,n}\) for every \(n\ge0\), an explicit form of the unit equation
whose earlier effective treatment is Bugeaud and Gy\H{o}ry's \cite[p.~68; \S5, pp.~76--79]{ArithBugeaudGyory1996}
(\IV, Theorem~\vn{thm:arith-s-unit}, p.~\vp{thm:arith-s-unit}). The constants are astronomically large. Effective Mordell and Siegel theorems are
already among the theorems of Alp\"oge and his collaborator \cite{AlpogeLean}, namely bounds for the heights of the points of a
plane curve of genus at least two, linear in its coefficient heights and in \(\log|\mathrm{disc}\,K|\) over fields of fixed degree
(\texttt{EffectiveMordell.lean}), such bounds over all number fields at once and for \(S\)-integral points
(\texttt{EffectiveMordellSharp.lean}), and \(\#C(K)\le\operatorname{ack}(11,g+r+5)\) (\texttt{UniformMordellCountSharp.lean}); what
Book~IV adds is the explicit bound through a Belyi map, in terms of its degree and Elkies's constants
(Theorem~\ref{thm:arith-mordell} and its analogue for integral points).
\section{Grothendieck's other questions that Book IV answers}\label{sec:questions}

\paragraph{The symmetry question of the \emph{Jeux de position} (cote~68).} For nonnegative finitely supported functions
\(f,g\) on a group \(G\), let \(f^\downarrow\) be the decreasing list of values and \(R(f,g)=\sum_jf^\downarrow_jg^\downarrow_j\).
Grothendieck calls the pair \((f,g)\) \emph{pr\'etass\'e} when \(\|f*g\|_\infty=R(f,g)\), and \emph{tass\'e} when replacing \(f\)
and \(g\) by functions with smaller partial sums of decreasing values can only decrease the partial sums of the convolution
(folios~14--16 and~18--21 \cite{GrothCote68}). Book~IV calls these peak-extremal and extremal, and answers his question whether
they are symmetric in the two factors: peak-extremality is symmetric on all pairs exactly when \(G\) is abelian, with an explicit
witness for every noncommuting pair; in \(\mathfrak S_3\) a pair can be extremal while the reversed pair is not even
peak-extremal; both conditions are preserved by \((f,g)\mapsto(\check g,\check f)\) and by translations
\((f,g)\mapsto(\delta_a*f,g*\delta_b)\) (\IV, Theorem~\vn{thm:conv-symmetry}, p.~\vp{thm:conv-symmetry}). The chapter's coset,
concentration and chain results were first posted as \hex{2612.00472v3}.

\paragraph{Elementary operations on product-one systems (cote~85).} Let \(F\) be the free profinite group on \(x,y\), with
\(h_0=x\), \(h_1=y\), \(h_2=(xy)^{-1}\). Grothendieck's elementary operations are the signed substitutions
\(h_i\mapsto h_{\sigma(i)}^{\operatorname{sgn}\sigma}\) and the independent unit powers on each pair of the \(h_i\) (the third being
determined by \(h_0h_1h_2=1\)) \cite[archive pp.~82--93]{GrothCote85}; let \(E\subset\operatorname{Aut}(F)\) be the closed subgroup
they generate and \(T\) the closure of \(\operatorname{Aut}(F_2)\). Then \(E\) contains the inner automorphisms and maps onto
\(\GL_2(\widehat\Z)\), and
\[
 T\subsetneq E\subsetneq\operatorname{Aut}(F),\qquad [E:T]=[\operatorname{Aut}(F):E]=2^{\aleph_0};
\]
in the group of unitriangular-type \(5\times5\) matrices over \(\mathbb F_2\) of order \(256\), the generating pairs \((X,Y_0)\) and
\((X,Y_1)\), \(X=1+E_{12}+E_{23}\), \(Y_t=1+E_{34}+E_{45}+tE_{25}\), lie in different elementary orbits but in one orbit of
\(\operatorname{Aut}(F)\) (\IV, Theorem~\vn{thm:prof-index}, p.~\vp{thm:prof-index}; the proof uses Roman'kov's theorem that the
automorphism group of a free pro-\(p\) group of rank two is not topologically finitely generated \cite[Corollary~2]{Romankov1993}). For the alternating group
\(A_4\), the elementary operations act on its \(96\) generating pairs, its \(8\) classes under simultaneous conjugation and its
\(4\) classes under all automorphisms through groups of orders \(110592\), \(48\) and \(24\), namely
\(I\rtimes\operatorname{AGL}_2(\mathbb F_3)\) with \(I\) the augmentation ideal of \(\mathbb F_2[\mathbb F_3^2]\),
\(\GL_2(\mathbb F_3)\) and \(\mathrm{PGL}_2(\mathbb F_3)\cong\mathfrak S_4\) (\IV, Theorem~\vn{thm:prof-A4}, p.~\vp{thm:prof-A4}).
Both theorems were first posted as \hex{2612.00006v3}; the counts and the three group orders for \(A_4\) were recomputed by an
independent program.

\paragraph{The ten products of Kummer classes (cote~72).} On scans~111--113 Grothendieck takes the base
\(S=\Spec\Z[x,y][1/(2xy\Delta)]\), \(\Delta=4-x-y\), lists four Kummer classes \(\varepsilon=\{-1\}\), \(a=\{x\}\), \(b=\{y\}\),
\(c=\{\Delta\}\) in \(H^1_{\mathrm{\acute et}}(S,\mathbb F_2)\), and asks about the independence of their ten products
\cite{GrothCote72}. The ring is a unique factorization domain with trivial Picard group and units \(\pm2^ax^by^c\Delta^d\), so
\(H^1_{\mathrm{\acute et}}(S,\mathbb F_2)\) has dimension five: his four classes are independent, and the missing class is
\(\kappa=\{2\}\) (\IV, Theorem~\vn{thm:five-kummer-generators}, p.~\vp{thm:five-kummer-generators}). The ten products of his four
classes satisfy exactly the three relations \(a^2=\varepsilon a\), \(b^2=\varepsilon b\), \(c^2=\varepsilon c\) and span a space of
dimension seven, with basis \(\varepsilon^2,\varepsilon a,\varepsilon b,\varepsilon c,ab,ac,bc\); with \(\kappa\), the products of
degree-one classes span a subspace of dimension ten of \(H^2\) (\IV, Theorem~\vn{thm:degree-two-kummer-products},
p.~\vp{thm:degree-two-kummer-products}, and Theorem~\vn{km:thm-product-factorization}, p.~\vp{km:thm-product-factorization}, where
seven real specializations, through Milnor's sign indicators, detect the seven products). The question is answered; no presentation
of all of \(H^2(S,\mathbb F_2)\) is claimed.

\paragraph{The associativity question for three-nets (cote~74).} A three-net is a triple of nonempty sets with a relation
\(\Gamma\subset E_1\times E_2\times E_3\) whose projections to any two factors are bijective. Grothendieck builds three-nets from
group bitorsors and asks whether an additional cyclic condition recovers associativity (scans~2--13 \cite{GrothCote74}). The
bitorsor construction is fully faithful, with essential image the group nets (\IV, Theorem~\vn{thm:coherent-bitorsors-full-faithful}
and Proposition~\vn{prop:group-net-essential-image}, pp.~\vp{thm:coherent-bitorsors-full-faithful}--\vp{prop:group-net-essential-image}).
His cyclic condition is the classical hexagonal closure condition, equivalent to the coincidence of left and right inverses in every
loop coordinatization (\IV, Theorem~\vn{thm:three-net-closure-inverses}, p.~\vp{thm:three-net-closure-inverses}), and it does not
force a group: the loop on \(\mathbb F_2^2\times\mathbb F_2\) with \((u,\epsilon)*(v,\eta)=(u+v,\epsilon+\eta+\delta_{u,s}\delta_{v,s})\),
\(s\ne0\), has hexagonal closure at every point, while every coordinatization of its net, after any permutation of the three classes,
fails both alternative laws (\IV, Theorem~\vn{thm:three-net-eight-all-coordinates}, p.~\vp{thm:three-net-eight-all-coordinates}).

\paragraph{The dodecahedron of pentagons (cote~74).} Scan~42 proposes a canonical combinatorial dodecahedron whose twelve faces are
the polygon structures on a five-element set \(E\) \cite{GrothCote74}. The count twelve is right, but there is no such construction
natural under all bijections of \(E\): the only \(\mathfrak S(E)\)-invariant simple graphs of valency five on the twelve polygons are
\(2K_6\) and \(K_{6,6}\) minus a perfect matching, and neither is icosahedral (\IV, Proposition~\vn{prop:pentagon-natural-icosahedron-obstruction},
p.~\vp{prop:pentagon-natural-icosahedron-obstruction}). With an orientation \(\omega\) of \(E\) chosen, the twelve compatible directed
five-cycles, joined when they share two arcs, do form an icosahedron, with reversal as its antipodal map; the dual dodecahedron is
natural for orientation-preserving bijections (\IV, Theorem~\vn{thm:directed-pentagon-icosahedron},
p.~\vp{thm:directed-pentagon-icosahedron}; compare Tarnai and Lengyel \cite[\S3, pp.~104--105]{TarnaiLengyel2018Truncated} and Makai
and Tarnai \cite[\S2]{MakaiTarnai2021Dodecahedral}). Both statements were recomputed by an independent program.

\paragraph{Conformal surgery (cote~67).} Canonical capping attaches to each geodesic boundary circle of a hyperbolic surface a flat
half-cylinder of the same circumference and fills its end by a marked point; sewing two such pointed disks leaves a tensor in the
product of their tangent lines. Grothendieck asks how these data recover the hyperbolic core, which tensors arise, and how the
hyperbolic metric changes when a collar is removed (scans~16--21 and 53--82 \cite{GrothCote67}). By Mondello's infinite-grafting
theorem every positive length vector gives exactly one canonical core \cite[Theorem~5.4, p.~660]{CSMondello}. Book~IV proves that
the logarithmic cap radii depend real-analytically and bijectively on the boundary lengths, with image exactly the set of logarithmic
radius vectors of systems of disjoint closed disks about the marked points, and it determines the exact image of equal-length
geodesic gluing (\IV, Theorems~\vn{thm:cs-working-radius-domain} and~\vn{thm:cs-working-radius-graph},
pp.~\vp{thm:cs-working-radius-domain}--\vp{thm:cs-working-radius-graph}). The normalized jet of order \(6\kappa+1\),
\(\kappa=2g-2+n\), of a single cap determines the whole length vector (\IV, Theorem~\vn{thm:cs-working-cap-finite-jets},
p.~\vp{thm:cs-working-cap-finite-jets}). The tangent tensor does not descend to isotopy classes of cuts: on a fixed labelled
four-punctured sphere an analytic separating circle and its isotopic geodesic give different canonical tensors (\IV,
Theorem~\vn{thm:cs-working-toric-isotopy}, p.~\vp{thm:cs-working-toric-isotopy}; the toric fibres are
Theorem~\vn{thm:cs-working-toric-fibers}). Removing a collar need not increase the hyperbolic metric: to first order in the width
\(\epsilon a_i\) the conformal factor is \(\epsilon h\) with \((\Delta_g-2)h=0\) and \(\partial_nh=a_i-a_i''\) on the boundary, and
oscillating cuts give a factor of both signs; on the pair of pants with three boundary lengths \(2\pi\), with \(\epsilon=10^{-14}\)
and \(a_1(s)=1+\tfrac12\cos(10^4s)\), the factor is below \(-2999\cdot10^{-14}\) at one point and positive at another (\IV,
Theorems~\vn{thm:cs-working-collar-nonorder} and~\vn{thm:cs-working-collar-explicit},
pp.~\vp{thm:cs-working-collar-nonorder}--\vp{thm:cs-working-collar-explicit}). These results were posted earlier in our papers
\hex{2612.00008v4} and \hex{2612.00005v8} (the radii, the gluing image and the finite jets), \hex{2612.00028v4} (the toric fibres
and the failure of isotopy descent) and \hex{2612.00007v1} (the collar).
\section{The other results of Book IV, at their places}\label{sec:placed}

Each entry says what the result is and where its proof is. Where a construction or a theorem is due to others, they are named;
Book~IV's part there is the form needed for Grothendieck's notes, with all maps and proofs.

\paragraph{Chapters 2--4, flags, triangulations and regular figures (pp.~4--112).} Besides Sections~\ref{sec:flags},
\ref{sec:regular} and~\ref{sec:tri}: an admissible map from a circle with six edges to one with three edges is two-sheeted over every
open stratum and does not commute with the top flag involution (Proposition~\vn{prop:flags-fold}, p.~\vp{prop:flags-fold}). For
\(m\ge4\) the valence-six torus on \((\Z/m)^2\) has automorphism group \((\Z/m)^2\rtimes D_6\) of order \(12m^2\)
(Theorem~\vn{thm:tri-torus}, p.~\vp{thm:tri-torus}); on the surfaces of Section~\ref{sec:tri}, triangle coverage is
equivalent to displacement at most three, with the octahedral exception (Theorem~\vn{thm:tri-displaced-star},
p.~\vp{thm:tri-displaced-star}). The map sending a Klein four-subgroup of the projective group to the six fixed points of its involutions is \(G/N\to G/H\); it is bijective outside
characteristic five and has five-element fibres there (Theorem~\vn{rf:thm:six-point-reconstruction},
p.~\vp{rf:thm:six-point-reconstruction}), with the octahedral splittings and the groupoid of paired six-point configurations
(Theorems~\vn{of:thm-splittings} and~\vn{og:thm-paired-groupoids}). At every odd level \(N\ge3\) the three generators of the generalized
Farey maps form a string C-group of type \(\{3,N\}\), so that their coset geometry is a regular abstract polyhedron, with its order,
cell counts, stabilizers and affine supports (Theorem~\vn{rf:thm-poly-adjoint-supports}, p.~\vp{rf:thm-poly-adjoint-supports}). The index \([\Gamma(m):\Gamma(n)]=(n/m)^3\prod_{p\mid n,\,p\nmid m}(1-p^{-2})\) for
\(m\mid n\), \(m,n>2\), replaces the degree written in the manuscript (Proposition~\vn{rf:prop-ring-farey-degree},
p.~\vp{rf:prop-ring-farey-degree}). Grothendieck's integral B\'ezout relation holds in the corrected form
\((F_{n-2}-UF_n)F_{n-1}+F_nF_{n+1}=1\) for every \(n\in\Z\), with the exact comparison with Hua's conventions
(Proposition~\vn{rf:prop-bezout-conventions}, p.~\vp{rf:prop-bezout-conventions}). For \(n=p^rm\), \(p\nmid m\), the reduction of
\(\Psi_n\) modulo \(p\) is a power of that of \(\Psi_m\) with explicit exponent and exact root multiplicities
(Proposition~\vn{rf:prop-trace-reduction-exact}, p.~\vp{rf:prop-trace-reduction-exact}). The oriented regular map
\((\SL_2(\Z/N)/\langle-I\rangle,X,Y)\) of type \((3,N)\) is given at every level \(N\ge2\) with its cells and genus
(Theorem~\vn{thm:farey-global-sign-map}, p.~\vp{thm:farey-global-sign-map}). The determinant of a quaternion algebra is trivialized through
tensor determinants, with an invariant orientation of its trace kernel (Theorem~\vn{qd:thm-determinant-orientation},
p.~\vp{qd:thm-determinant-orientation}), and the ternary conic of the parameter scheme is smooth exactly where
\((a_0+2)(a_1+2)(a_0+a_1)\) is a unit (Theorem~\vn{cp:thm-smooth-conic-open}, p.~\vp{cp:thm-smooth-conic-open}).

\paragraph{Chapters 5--10, quadratic algebras over any base: the notes of cote~84 (pp.~113--408).} Grothendieck's notes on
quadratic forms (from 1982) \cite{GrothCote84} build quadratic algebras, their products, and extensions twisted by a parameter
\(\chi\), over an arbitrary base. Book~IV proves them over every commutative ring, characteristic two included. Involutions on
modules without two-torsion are classified by their eigenspaces glued modulo two; over a principal ideal domain the nonsplit
rank-two classes are indexed by \((k/2k)^\times/\operatorname{im}k^\times\): one over \(\Z\), three over
\(\Z[(1+\sqrt{-11})/2]\) (Propositions~\vn{igl:prop-eigenspace-gluing} and~\vn{igl:prop-integral-conjugacy},
pp.~\vp{igl:prop-eigenspace-gluing}--\vp{igl:prop-integral-conjugacy}). The polar identity \(Q_N(\varphi_N(x))=-N(x)\delta_N\) holds
over every ring; the tensor norm is universally injective exactly when \((2,t_1,t_2)\) is the unit ideal; the two tensor pushouts are
in perfect duality (Theorems~\vn{bp:thm-polar-identity}--\vn{bp:thm-paired-pushouts}, pp.~\vp{bp:thm-polar-identity}--\vp{bp:thm-paired-pushouts}).
The relative norm of a product of quadratic algebras is constructed over every base, is multiplicative as a polynomial law through
a nonflat algebra, and is transitive in towers (Theorems~\vn{rn:thm-quadratic-norm}, \vn{rn:thm-polynomial-law}
and~\vn{rn:thm-towers}, pp.~\vp{rn:thm-quadratic-norm}--\vp{rn:thm-towers}). The five axioms of the manuscript's recapitulation do
not imply multiplicativity: they hold on an algebra of sixteen elements whose norm fails to be multiplicative even on units
(Proposition~\vn{qac:prop-five-axiom-counterexample}, p.~\vp{qac:prop-five-axiom-counterexample}). The scalar section sought on
cote~84 exists in every characteristic under its compatibility data (Theorem~\vn{tqp:thm-scalar-section},
p.~\vp{tqp:thm-scalar-section}); the unrestricted inverse construction for three quadratic covers fails already over \(\QQ\)
(Proposition~\vn{iqc:prop-no-relative-structure}, p.~\vp{iqc:prop-no-relative-structure}). The products of \(\chi\)-split extensions
are functorial, their two versions are strictly comparable exactly when \(2b\in\chi\operatorname{Hom}(M,L)\), and they form a
symmetric monoidal structure with global descent (Theorems~\vn{chi:thm-product-functors}, \vn{scc:thm-strict-comparison},
\vn{cm:thm-split-coherence} and~\vn{cm:thm-global-unit-descent}, pp.~\vp{chi:thm-product-functors}--\vp{cm:thm-global-unit-descent});
for \(\gamma\chi=2\) the two finite projective extension products are in perfect duality (Theorem~\vn{ecd:thm-perfect-product-duality},
p.~\vp{ecd:thm-perfect-product-duality}), and the tensor boundary rows are pure under Grothendieck's universal-injectivity hypothesis
(Theorem~\vn{ptb:thm-pure-boundaries}, p.~\vp{ptb:thm-pure-boundaries}). The \'etale locus of a quadratic product is the intersection
of the two \'etale loci (Proposition~\vn{etp:prop-etale-product}, p.~\vp{etp:prop-etale-product}). The fourteen monomial subalgebras of the
triple product, seven of rank two and seven of rank four, have the incidence of the Fano plane (Theorem~\vn{fnt:thm-fano},
p.~\vp{fnt:thm-fano}). Every binary form has a canonical algebra (Theorem~\vn{cfa:thm-canonical-algebra},
p.~\vp{cfa:thm-canonical-algebra}); the correspondence between primitive binary forms and quadratic algebras with invertible modules
is Wood's \cite[Theorem~1.5]{Wood2011GaussC7}, and Book~IV gives the inverse constructions of cote~84, scans~24--25, and the
comparison of variables, with the norm-frame torsor in characteristic two (Theorems~\vn{pfe:thm-equivalence}
and~\vn{pfe:thm-norm-torsor}, pp.~\vp{pfe:thm-equivalence}--\vp{pfe:thm-norm-torsor}). Automorphisms acting by \(-1\) on the scalar
quotient are classified by \(2\alpha=0\), \(\alpha(\alpha-b)=0\) (Theorem~\vn{nca:thm-parameters}, p.~\vp{nca:thm-parameters}); on a
base where two is injective, the line, the discriminant and the trace parity recover the groupoid of quadratic algebras
(Theorem~\vn{dpr:thm-parity-classification}, p.~\vp{dpr:thm-parity-classification}); in characteristic two,
\(u\mapsto u^2+Tu\) is finite locally free of rank two and fppf surjective, and gives the quadratic torsors and their products
(Theorems~\vn{ctt:thm-additive-torsors} and~\vn{ctt:thm-product-torsor}, pp.~\vp{ctt:thm-additive-torsors}--\vp{ctt:thm-product-torsor}).
The correspondence between quaternion algebras and conics is Voight's \cite[Theorem~5.2.5, Corollary~5.5.2 and
Theorem~5.6.8]{VoightQuaternion2021}; Book~IV writes out all its maps and inverse constructions (Theorem~\vn{qcc:thm-equivalence},
p.~\vp{qcc:thm-equivalence}).

\paragraph{Chapter 11, basis triangles (pp.~409--453).} Besides Section~\ref{sec:basis}: a common edge determines the separated gauge
parameter (Proposition~\vn{bt:prop-common-edges-gauge}, p.~\vp{bt:prop-common-edges-gauge}); the orbit correspondences for Conrad's
hexagonal figures \cite{KeithConradSL2ZC6} (Example~\vn{bt:ex-conrad-hexagon-action}, p.~\vp{bt:ex-conrad-hexagon-action}); signed faces
(Proposition~\vn{bt:prop-basis-signed-faces}, p.~\vp{bt:prop-basis-signed-faces}); scalar intersections in an edge stabilizer, with
the tetrahedral case (Proposition~\vn{btri:prop-scalar-stabilizer-intersections}, p.~\vp{btri:prop-scalar-stabilizer-intersections}).

\paragraph{Chapters 12--13, plane regions and polygons: cote~71 (pp.~454--496).} Two open sets are complementary regular opens exactly
when they are disjoint, have dense union and the same boundary (Theorem~\vn{rop:thm-regular-local-closed},
p.~\vp{rop:thm-regular-local-closed}); triples of disjoint regular opens with dense union whose three closures have no common point
correspond to regular closed sets with two marked open parts (Theorem~\vn{trc:thm-three-regions}, p.~\vp{trc:thm-three-regions}); for a theta graph
in a surface, the complement has three components exactly when two, equivalently all three, of its cycles separate
(Theorem~\vn{thm:theta-separation}, p.~\vp{thm:theta-separation}). The leaves of cote~71 include a memoir on the polygonal Jordan
theorem whose byline the scans leave uncertain (Contou- or Coutou-Carr\`ere, 1976) \cite{ContouCoutouCarrere1976JordanMemoir}; Book~IV
proves its claims. Every simple polygon has at least three nonflat good vertices, at least two with interior neighbour triangles, both
bounds sharp (Theorem~\vn{thm:polygon-three-good-vertices}, p.~\vp{thm:polygon-three-good-vertices}; the two-ear theorem is
Meisters's and the exterior-pocket argument Toussaint's \cite{Meisters1975,Toussaint1991}); a polygon with at least four vertices has
an interior diagonal with its subdivision vertices kept (Theorem~\vn{thm:polygon-interior-diagonal-subdivisions},
p.~\vp{thm:polygon-interior-diagonal-subdivisions}); and when two simple polygons meet in exactly one arc, their remaining arcs form a simple polygon and exactly one of
the listed positions occurs (Theorem~\vn{thm:polygon-common-arc-gluing}, p.~\vp{thm:polygon-common-arc-gluing}).

\paragraph{Chapters 15--25, three splittings and the twenty-seven lines: cote~74 (pp.~504--629).} Central extensions with three
prescribed splittings are classified by quadratic functions whose polar is the commutator pairing
(Theorem~\vn{thm:three-splittings-quadratic-classification}, p.~\vp{thm:three-splittings-quadratic-classification}). Cote~74 works on
the twenty-seven lines of a cubic surface in coordinates of its own and records the numbers \(720\), \(120\) and~\(40\); the classical
configurations are described by Elsenhans and Jahnel and by Dolgachev and Duncan \cite{ElsenhansJahnel2011Steiner,DolgachevDuncan2019Cubic},
and Book~IV gives the maps behind the manuscript's counts. In Grothendieck's coordinates the line graph is strongly regular with
parameters \((27,10,1,5)\) (Theorem~\vn{thm:cubic-partial-section-model}, p.~\vp{thm:cubic-partial-section-model}); there are \(72\)
roots and \(72\) sixes, the Weyl group of order \(51840\) is the full automorphism group, and the \(720\) independent triples form one
orbit, each in exactly two sixes (Theorem~\vn{thm:cubic-sixers-weyl-action}, p.~\vp{thm:cubic-sixers-weyl-action}); the \(36\)
double-sixes correspond by complement to the induced Kneser graphs \(KG(6,2)\) (Theorem~\vn{thm:cubic-double-six-complement},
p.~\vp{thm:cubic-double-six-complement}); there are \(720\) ordinary hexagons, with every marked count
(Theorem~\vn{thm:cubic-ordinary-hexagon-counts}, p.~\vp{thm:cubic-ordinary-hexagon-counts}), and \(6480\) bicarr\'es in one orbit
(Theorem~\vn{thm:cubic-bicarre-envelope}, p.~\vp{thm:cubic-bicarre-envelope}). Hexagons are equivalent to torsor data
\((X,E,E',\varphi)\) with \(|X|=3\), \(|E|=|E'|=2\) (Theorem~\vn{thm:symmetric-hexagon-torsor-model},
p.~\vp{thm:symmetric-hexagon-torsor-model}); nine-point grids have universal envelopes (Theorem~\vn{thm:cubic-square-envelope},
p.~\vp{thm:cubic-square-envelope}); the six pentads of a six-element set, Sylvester's totals, carry the incidence duality of the
Kneser geometry (Theorem~\vn{thm:kneser-pentad-incidence-duality}, p.~\vp{thm:kneser-pentad-incidence-duality}); the fifteen flag
groupoids and the intrinsic models \(\mathcal C_3\simeq\mathcal P_{2,2,2}\simeq\mathcal E_2\times\mathcal E_4\) of the cube are given
in Theorems~\vn{thm:trialitarian-all-flag-groupoids} and~\vn{thm:abstract-cube-intrinsic-groupoids}
(pp.~\vp{thm:trialitarian-all-flag-groupoids} and~\vp{thm:abstract-cube-intrinsic-groupoids}).

\paragraph{Chapter 26, pinned quadratic models (pp.~630--737).} A pinned module is a free module with a basis
\(s_0,\dots,s_{n+1}\) and operators \(\tau_i=I+a_i\phi_i\), \(a_i=s_{i+1}-s_i\). Book~IV gives its rigid model
(Theorem~\vn{pin:thm-rigid-model}, p.~\vp{pin:thm-rigid-model}), the invariant quadratic forms with their full coefficient scheme
(Theorem~\vn{qrd:thm-invariant-forms}, p.~\vp{qrd:thm-invariant-forms}), the odd-rank orthogonal quotient
(Theorem~\vn{oqs:thm-odd-quotient}, p.~\vp{oqs:thm-odd-quotient}), the Hurwitz identities \(t^{2k}=\operatorname{Int}((ab)^k)\) for
\(t(a)=aba^{-1}\), \(t(b)=a\) (Theorem~\vn{hrf:thm-hurwitz}, p.~\vp{hrf:thm-hurwitz}), the continuant expansion
\(L_r=\sum_J(-1)^{|J|}2^{r-2|J|}\prod_{j\in J}B_j\) over matchings with its integral parity (Theorem~\vn{awc:thm-matching-parity},
p.~\vp{awc:thm-matching-parity}), the smoothness opens of the two quadrics (Theorem~\vn{pqs:thm-smoothness},
p.~\vp{pqs:thm-smoothness}), condensation for the boundary continuants (Theorem~\vn{pdm:thm-condensation},
p.~\vp{pdm:thm-condensation}) and the exact criterion for strong split pinning (Theorem~\vn{thm:split-pinning-equivalence},
p.~\vp{thm:split-pinning-equivalence}).

\paragraph{Chapters 27--30, characteristic classes of quadratic bundles (pp.~738--865).} The Whitney recursion needs a scale:
\(f_i=a_i+h_if_{i+1}\) with \(h_i=D_{i+2}/D_{i+1}\) is an orthogonal basis with \(q(f_i)=q_iD_i/(2D_{i+1})\)
(Theorem~\vn{thm:scaled-whitney-recursion}, p.~\vp{thm:scaled-whitney-recursion}); a global unit vector splits off
\(\mathcal O_S\perp F\) and removes the top class (Theorem~\vn{thm:unit-vector-top-class}, p.~\vp{thm:unit-vector-top-class}); the
even Clifford algebra of \(\langle1,A,B\rangle\) is the quaternion algebra \((-A,-B)\), with the obstruction for its conic
(Theorem~\vn{thm:even-clifford-conic-obstruction}, p.~\vp{thm:even-clifford-conic-obstruction}). On \(\mathbb P^d_{\C}\), with \(N\)
the least power of two above \(d\), the mod-two total Chern class of every algebraic vector bundle is \((1+ht)^{\mu}\) for a unique
\(\mu\in\Z/N\) (Theorem~\vn{thm:projective-finite-chern-exponent}, p.~\vp{thm:projective-finite-chern-exponent}); every \(\mu\) occurs
in rank \(d\), and \(\mu=N-1\) in no smaller rank (Theorem~\vn{thm:projective-optimal-uniform-chern-rank},
p.~\vp{thm:projective-optimal-uniform-chern-rank}); for odd \(d\ge3\) the exponent \(-2\) is realized in rank \(d-1\), by a
bundle with a nondegenerate alternating form, and in no smaller rank (Theorem~\vn{thm:projective-negative-even-exponent-minimal-rank},
p.~\vp{thm:projective-negative-even-exponent-minimal-rank}). The mod-two cohomology ring of the space of nondegenerate quadratic forms
on a vector bundle is computed, with its integral, rational and complex fibres (Theorem~\vn{thm:vector-bundle-universal-quadratic-ring}
and Corollary~\vn{thm:integral-universal-cohomology-ring}, pp.~\vp{thm:vector-bundle-universal-quadratic-ring}--\vp{thm:integral-universal-cohomology-ring}),
and so are the kernel and image of the generic restriction, of dimensions \(2^n-n-1\) and \(n+1\)
(Theorem~\vn{thm:universal-generic-restriction}, p.~\vp{thm:universal-generic-restriction}).

\paragraph{Chapter 31, incidence and order: cotes~76 and~87 (pp.~866--910).} For a thin ranked incidence poset, deleting ranks maps the
flags modulo the reflections at the deleted ranks onto the partial flags, with its fibres described exactly (Theorem~\vn{io:thm-residues},
p.~\vp{io:thm-residues}); a finite poset built from a homology sphere shows, through Cannon's double suspension theorem,
that topological lower spheres do not force spherical intervals (Theorem~\vn{io:thm-topological-control}, p.~\vp{io:thm-topological-control}); ordered
general-position arrangements of five projective lines have parameter space \(uv(u-1)(v-1)(u-v)\ne0\)
(Proposition~\vn{arr:prop-five-line-parameters}, p.~\vp{arr:prop-five-line-parameters}); and an embedded connected graph on a
surface of genus \(g\) satisfies \(g-1=\tfrac12\sum_j(2g_j-2+\nu_j)+\tfrac12(\lambda-1)\) (Proposition~\vn{sge:prop-graph-euler},
p.~\vp{sge:prop-graph-euler}).

\paragraph{Chapters 32--35 (pp.~911--1076).} Besides Sections~\ref{sec:mordell} and~\ref{sec:questions}: the sharp weighted two-point
profile on every group (Theorem~\vn{thm:conv-two-point}, p.~\vp{thm:conv-two-point}) and the chain-boundary and coset theorems
(Theorems~\vn{thm:conv-chain-boundary} and~\vn{thm:conv-cosets}, p.~\vp{thm:conv-cosets}); the regular representation of \(C_p\)
has total Chern class \(1-\xi^{p-1}\) (Proposition~\vn{crg:prop-regular-chern}, p.~\vp{crg:prop-regular-chern}); Deligne's weights
give Katz and Messing's algebraic K\"unneth projectors by explicit polynomials (Theorem~\vn{fcp:thm-projectors},
p.~\vp{fcp:thm-projectors}). In Chapter~34, besides the conformal surgery of
Section~\ref{sec:questions}, the radius of the geodesic capping construction is an explicit real-analytic diffeomorphism of the
boundary length \(\ell\in(0,\infty)\) onto \((0,4)\) (Theorem~\vn{thm:cs-working-cap-exact}, p.~\vp{thm:cs-working-cap-exact}),
and a connected open subset of a Riemann surface is hyperbolic except in an explicit list of
cases (Theorem~\vn{oc:thm-open-complements}, p.~\vp{oc:thm-open-complements}). The Belyi data of Section~\ref{sec:mordell} are
normalized and given an integral model in Propositions~\vn{prop:arith-normalized}--\vn{prop:arith-cleaning}
and~\vn{prop:arith-integral-model}.

\paragraph{Chapters 36--38, section schemes, connections and scalar transport: cotes~91 and~93 (pp.~1077--1139).} Grothendieck's
section scheme is representable for proper flat finitely presented \(X\to S\) and separated \(P\to X\) locally of finite presentation
(Theorem~\vn{rs:thm-section-scheme}, p.~\vp{rs:thm-section-scheme}); constructibility descends along surjections under a
retrocompactness condition (Theorem~\vn{rs:thm-constructible-descent}, p.~\vp{rs:thm-constructible-descent}); generic Tor vanishing holds
over every Noetherian base, nonreduced ones included (Theorem~\vn{gf:thm-generic-tor}, p.~\vp{gf:thm-generic-tor}). Projective
coefficients obey an integral chain rule and transform as quadratic differentials under a change of parameter (Theorem~\vn{pc:thm-hasse},
p.~\vp{pc:thm-hasse}); the inverse Cartier map is given for an arbitrary relative basis (Theorem~\vn{pc:thm-relative-cartier},
p.~\vp{pc:thm-relative-cartier}); scalar extension along a field inclusion is exact and faithful with its tensor and dual transport
(Theorem~\vn{st:thm-transport}, p.~\vp{st:thm-transport}).

\paragraph{Chapters 39--43, cubic lines, reflections, frames and the cubic graph: cotes~69, 70 and~72 (pp.~1140--1265).} All sixes of
the line configuration and its full automorphism group (Theorem~\vn{cl:thm-sixes-group}, p.~\vp{cl:thm-sixes-group}), with the root
pairings in every rank (Theorems~\vn{cl:thm-A-pairings}--\vn{cl:thm-primed-A}); the quadratic ratio and reflection trace on a
module of rank two (Proposition~\vn{pr:prop-reflection-ratio}, p.~\vp{pr:prop-reflection-ratio}); for \(n\ge2\) the only invariant
projective subspaces of a marked frame are the four obvious ones exactly when every \(\beta_i\ne0\) (Proposition~\vn{mf:prop-four},
p.~\vp{mf:prop-four}); the fifth Kummer class and the source's quadratic basis (Theorem~\vn{km:thm-parity-basis}
and Corollary~\vn{km:cor-source-polynomials}); the hexagons, bitriangles, classical nine-line arrays and Steiner complexes of the cubic graph,
the last with Dolgachev's stabilizers (Theorem~\vn{cg:thm-hexagons} and Propositions~\vn{cg:prop-classical-nine-line}
and~\vn{cg:prop-steiner-partitions}, pp.~\vp{cg:thm-hexagons}--\vp{cg:prop-steiner-partitions}).

\paragraph{Chapters 44--49 and Appendix~A (pp.~1266--1400).} Book~IV lists no new result from Chapters~44 and~45. For a regular
quadratic space of dimension \(2d+\rho\) the stabilizers of isotropic flags of cote~77 are written in coordinates, with the
dimensions of their geometric fibres (Theorem~\vn{c20:dimensions}, p.~\vp{c20:dimensions}). Real regular polygons up to affine
isomorphism are classified by roots of unity \(\zeta\ne\pm1\), with the rotation parameter and the two excluded classes of order two
(Theorems~\vn{c78:real-affine-classification}--\vn{c78:real-order-two-correction}, pp.~\vp{c78:real-affine-classification}--\vp{c78:real-order-two-correction}).
The stellar power \(\psi_r\) of an \(n\)-gon is a polygon exactly when \(\gcd(n,r)=1\), and of an infinite polygon exactly when
\(r=\pm1\) (Proposition~\vn{c22:stellar-powers}, p.~\vp{c22:stellar-powers}). Beyond four vertices, Grothendieck's orbits on cote~78 lie on a unique
conic, by Godsil's five-point theorem \cite[p.~53]{GodsilFiniteGeometryC5}; Book~IV computes the complete kernel of quadratic
evaluation over every field, the exceptional parameters included (Theorem~\vn{c23:unique-conic}, p.~\vp{c23:unique-conic}). Appendix~A determines the finite sign quotients of the basis-triangle groups and their actions on primitive
columns: the complete group over \(\Z/4\), five centralizers generating the alternating group, the determinant-sign group over the
field, and the full octahedral and icosahedral actions (Propositions~\vn{bt:prop-four-sign-quotient},
\vn{bt:prop-five-determinant-one}, \vn{bt:prop-five-sign-quotient}, \vn{bt:prop-octahedral-column-realization}
and~\vn{bt:prop-icosahedral-column-realization}, pp.~\vp{bt:prop-four-sign-quotient}--\vp{bt:prop-icosahedral-column-realization}).
\section{What is open}\label{sec:open}

\paragraph{Dimension five.} Book~IV leaves open whether an algorithm decides if a finite cartographic \(G_5\)-set is the full flag
set of an admissibly filtered topological \(5\)-manifold (\IV, Question~\vn{q:flags-five}, p.~\vp{q:flags-five}). The criterion of
Theorem~\ref{thm:flags-recognition} still holds in this dimension. Its tests now include the recognition of \(4\)-spheres and the
simple connectivity of the four-dimensional vertex links, and whether the \(4\)-sphere is algorithmically recognizable is itself
open \cite[Introduction]{JoswigLutzTsuruga2022}. Book~IV does not claim that the question is equivalent to \(4\)-sphere recognition.
In every other dimension Grothendieck's cartographic question is settled: decidable for \(n\le4\), undecidable for \(n\ge6\)
(Section~\ref{sec:flags}).

\paragraph{The universal kernels of cote~85.} For the elementary operations on product-one systems, Book~IV proves by explicit
relations that the universal kernels are nontrivial, but it does not determine them; the geometric questions for \(A_5\) and for
ambient normalizers need representation maps of their own, which Book~IV does not construct (\IV, Chapter~33, the section on finite
certificates and remaining questions, from p.~\vp{rem:prof-orbit-refinement}). The tetrahedral images of
Section~\ref{sec:questions} settle exactly the three marking spaces stated there.

\end{document}